\documentclass[11pt,a4paper]{article}

\usepackage[margin=2.25cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}

\newcommand{\dd}{\mathrm{d}}

\title{\bfseries Beyond Static Single-Carrier Minimal Coupling: Dimension-5 Pauli Barriers, Light-Front Compositeness, Charged Non-Abelian Back-Reaction, Relativistic ADM Virial Bounds, and Gauged-NJL Truncations}

\author{Rongzhen Dai\thanks{Independent Researcher, Yangzhou, Jiangsu, China. E-mail: \texttt{dairongzhen3@gmail.com}; ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}.}}

\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
Companion Parts~I and~II of this series~\cite{paper301_v9,paper302_v8} derived mass-hierarchy exclusions, static magnetic-moment radius bounds ($386.61\ \mathrm{fm}$ causal; $579.91\ \mathrm{fm}$ spherical $s_{1/2}$), single-$U(1)$ spin-charge parity obstructions, and active-pulse current-sign recovery strictly within a \emph{static, single-carrier, minimally coupled Abelian} field contract. This Part~III study systematically audits four natural extensions beyond that contract---dimension-5 Pauli dipole couplings, multi-carrier opposite-sign systems and covariant two-body light-front compositeness, non-Abelian $SU(2)$ monopoles and charged Julia--Zee dyons paired with general-relativistic Finster--Smoller--Yau singlet gravity and anomaly-constrained $\mathrm{Spin}^c$ parity, and a 4D Euclidean rainbow-ladder plus Hartree-tadpole (gauged-NJL) Schwinger--Dyson truncation---carefully separating model-independent theorems from conditional, ansatz-dependent, or truncation-specific conclusions.

\textbf{Pillar~1 (Dimension-5 Pauli Coupling).} Adding $\mathcal{L}_{\mathrm{Pauli}}=-\frac{\mu_P}{2}\bar\psi\sigma^{\mu\nu}F_{\mu\nu}\psi$ modifies the conformal virial identity to $E = m_0 B + 2U_2 - 2U_6 + \mathcal{I}_{P,E} + \mathcal{I}_{P,M}$ while preserving $\langle W_{\mathrm{em}+P}\rangle = 2D$ and $E-\omega = H_\phi - D$. Combining Helmholtz projection with Lieb's sharp Hardy--Littlewood--Sobolev constant~\cite{lieb1983} and Talenti's Sobolev constant~\cite{talenti1976} yields $K_{\mathrm{HLS}}/S = 1/(3\pi)$ and caps scalar-free ($\vec\phi\equiv\vec 0$) sub-cutoff spectral-gap mass ratios at $|E_h|/|E_l| \le 1.020125$ ($\mathbf{A}\equiv\mathbf{0}$, $P\le\Lambda_P := |\mu_P|^{-1}$) and $\le 1.000443$ (general 3D fields, $P\le\Lambda_P/5$). Attempting to absorb $g_e$ below Bourilkov's charge-radius scale $R_{\mathrm{eff}} = 2.8\times 10^{-4}\ \mathrm{fm}$~\cite{bourilkov2025} forces $\Lambda_P \le 3.37101\ \mathrm{MeV}$. Evaluating all 16 massless helicity amplitudes of tree-level $e^+e^-\to\gamma\gamma$ with exact Wigner $d^2_{m,m'}(\theta)$ functions confirms that two-photon Bose exchange symmetry~\cite{choi2021} annihilates the antisymmetric final state $|A\rangle$ identically ($A_2^{\mathrm{full}}|A\rangle\equiv\mathbf{0}$), yielding an \emph{exact rank-1} Landau--Yang-compliant $J=2$ transition submatrix $A_2^{\mathrm{full}} = A_2^{\mathrm{QED}} + A_2^{\mathrm{cross}} + A_2^{\mathrm{Pauli}}$ populating exclusively the Bose-symmetric final state $|S\rangle = \frac{1}{\sqrt{2}}(|+-\rangle + |-+\rangle)$ with unique nonzero singular value $\sigma_{\max}(A_2^{\mathrm{full}}) = \sqrt{\frac{\mu_P^4 s^2 + 14e^2\mu_P^2 s + 16e^4}{1152\pi^2}}$. Imposing exact partial-wave unitarity $\sigma_{\max}(A_2^{\mathrm{full}})\le 1/2$ forces the single exact critical ceiling $\sqrt{s_{\mathrm{unit}}} \le \bigl(\sqrt{33e^4+288\pi^2} - 7e^2\bigr)^{1/2}\Lambda_P \le 24.4660\ \mathrm{MeV}$ (64-digit: $24.465993\ \mathrm{MeV}$; pure-Pauli alone: $\le 24.6141\ \mathrm{MeV}$)---over $8{,}460\times$ below LEP-II $e^+e^-\to\gamma\gamma$ data at $\sqrt{s}=207\ \mathrm{GeV}$~\cite{l32002}. Across 31 spherical electrostatic ($\mathbf{A}\equiv\mathbf{0}$) boundary-value problems (BVPs) and 36 axisymmetric spectral-Galerkin BVPs (33 with $\mathbf{A}\neq\mathbf{0}$ and 3 $K=0$ electrostatic anchors), the 12 $K=2$ production sweeps verify full 3D Theorem~1A to $\le 3.13\times 10^{-13}$, Amp\`ere balance $Q_m+\mathcal{I}_{P,M}=2E_{\mathrm{mag}}$ to $\le 1.24\times 10^{-14}$, and angular convergence $|\Delta E(K_2\to K_3)|\le 6.56\times 10^{-13}$ (all 33 $\mathbf{A}\neq\mathbf{0}$ solves including coarse radial grids: Theorem~1A $\le 1.85\times 10^{-11}$, Amp\`ere $\le 2.21\times 10^{-13}$).

\textbf{Pillar~2 (Multi-Carrier Screening and Covariant Two-Body Light-Front Bounds).} Conditioned on static per-carrier electrostatic stability caps ($q_{\max}/e \approx 8.361000$ squared-Dirac; $137.036$ point-Coulomb), static opposite-sign screening requires $K_{\min} \ge 165{,}140$ ($247{,}710$ in $s_{1/2}$) carriers at $R_{\mathrm{abs}}=2.8\times 10^{-4}\ \mathrm{fm}$ ($10{,}075/15{,}113$ at $137e$), verified across 16 coupled 2-carrier BVPs (virial $\le 2.71\times 10^{-13}$). Passing to covariant two-body light-front Fock space genuinely removes the static radius wall via kinematic $F_1(0)=1$, with $|F_2(0)| \le 2M\sqrt{p_{\mathrm{flip}}(1-p_{\mathrm{flip}})}\,R_{\perp,0}$ specializing Burkardt's GPD inequality~\cite{burkardt2004} (saturated to $2.23\times 10^{-16}$). Because scattering probes the Dirac radius $R_1 = \sqrt{\frac{3}{2}\langle(1-x)^2\mathbf{b}_\perp^2\rangle}$ rather than relative separation $b_{\mathrm{rms}} = \sqrt{\langle\mathbf{b}_\perp^2\rangle_{\mathrm{rel}}}$, we prove the exact strengthened inequality $\Delta_{\mathrm{FT}} \ge \frac{3 c_x^2}{2 M^2 R_1^2} + \frac{m_1^2}{M^2}\langle\frac{1}{x}\rangle + \frac{m_2^2}{M^2}\langle\frac{1}{1-x}\rangle$ ($c_x := \langle\sqrt{(1-x)/x}\rangle$), cleanly clearing the $\Lambda=470\ \mathrm{GeV}$ Gaussian benchmark ($3.61184\times 10^{12} \le 4.22986\times 10^{12}$). Crucially, on the Beta$(a,2)$ endpoint family where $\langle 1/(1-x)\rangle = a+1$, any fixed positive neutral-spectator mass $m_2 > 0$ forces $\Delta_{\mathrm{FT}} \ge (a+1)m_2^2/M^2 \to \infty$ as $a\to\infty$ (verified across 30 massive-spectator scans): the $x\to 1^-$ escape requires a massless or ultra-light spectator ($m_2 \ll M/\sqrt{a}$).

\textbf{Pillar~3 (Coupled Charged $SU(2)$ Dyons, Charged Zero-Mode Trichotomy, FSY Singlet GR, and Complete 3-Branch Anomaly Analysis).} Separating bosonic spin-from-isospin ($J=1/2$)~\cite{jackiw1976prl} from the spin-$0$ ($J=0$) Dirac zero mode carrying fractional fermion number $N_F=\pm 1/2$~\cite{jackiw1976prd,wang2019}, we prove that pure spatial inversion $\mathcal{P}_0:\mathbf{r}\mapsto-\mathbf{r}$ anticommutes identically with the full 3D $8\times 8$ charged-dyon Dirac Hamiltonian $\{\mathcal{P}_0,H_D(K,H,J)\}\equiv 0$, yielding a sharp three-regime trichotomy for $\omega=0$ charged-dyon zero modes (always with zero classical back-reaction on $K,H,J$): (i)~for $y>\frac{1}{2}|\sin\gamma|$, a unique exponentially decaying $L^2$ zero mode exists in both BPS ($\lambda_H=0$) and non-BPS ($\lambda_H>0$) dyons, with exact BPS closed form $W_q=(y-\kappa_0)/(2y)$ ($\kappa_0=\sqrt{y^2-\frac{1}{4}\sin^2\gamma}$) and $r_{\mathrm{rms}}|_{\mathrm{BPS},\,y_{\mathrm{JR}}=1/2}\equiv\pi\sec\gamma$; (ii)~at the exact critical threshold $y=\frac{1}{2}|\sin\gamma|$ ($\gamma\neq 0$), BPS ($\lambda_H=0$) admits no $L^2$ zero mode (its massless Higgs $1/r$ tail cancels the electric $1/r$ tail, leaving a non-$L^2$ resonance $\tanh(\frac{r\cos\gamma}{2})\to 1$), whereas non-BPS ($\lambda_H>0$) retains an unscreened $1/r$ electric Coulomb tail~\cite{volkov2003} producing an exact modified-Bessel stretched-exponential $L^2$ bound state $u\sim K_{i|Q_E|}(\sqrt{2|\sin\gamma|\,|Q_E|\,r})$ ($r_{\mathrm{rms}}=13.800770479$ at $\lambda_H=0.5, \gamma=0.5, y_c=0.2397127693$ across $L=1600,3200$); and (iii)~for strictly sub-critical $0<y<\frac{1}{2}|\sin\gamma|$, no $L^2$ zero mode exists in either BPS or non-BPS dyons (oscillatory continuum). This trichotomy is verified across 8 pure-magnetic plus 26 charged-dyon $\omega=0$ zero-mode BVPs (8 gapped BPS to $\le 1.03\times 10^{-12}$, 6 gapped non-BPS, 4 gapped convergence solves with $|\Delta r_{\mathrm{rms}}|\le 2.00\times 10^{-15}$, and 8 critical non-BPS solves with ODE residual $\le 1.01\times 10^{-12}$ and $|\Delta r_{\mathrm{rms}}(1600\to 3200)|=5.12\times 10^{-13}$). For massive $\omega>0$ bound states, we solve 5 pure-magnetic ($J\equiv 0$) coupled BVPs plus \emph{6 genuinely charged ($\gamma>0, J\neq 0$) production Julia--Zee dyon} BVPs (paired with 1 $\gamma=0$ reference anchor and 4 same-parameter convergence solves across $N\in\{300,550,1000\}, L\in\{35,55\}$ yielding $|\Delta E_{\mathrm{tot}}|\le 1.78\times 10^{-15}$, $|\Delta\omega|\le 8.89\times 10^{-16}$, $|\Delta Q_E|=0$; coupled spatial virial $\le 5.53\times 10^{-12}$; non-Abelian Gauss balance $\le 4.72\times 10^{-16}$), verifying the canonical Belinfante first law $\dd E_{\mathrm{tot}}/\dd Q_E = \sin\gamma/\alpha_{SU(2)}$ to $6.68\times 10^{-6}$. In full static spherical general relativity, adopting the physically consistent \emph{Finster--Smoller--Yau two-fermion antiparallel $j=1/2$ singlet} ($N_f=2$, $m_j=\pm 1/2$) cancels the azimuthal current $j_+^{\hat\varphi}+j_-^{\hat\varphi}\equiv 0$ identically, gives the exact Dirac tangential pressure $p_t^{\mathrm{Dirac}} = -T_{\mathrm{Dirac}}^{\hat\theta}{}_{\hat\theta} = \frac{G F}{2\pi r^3 N}$~\cite{finster1999prd}, yields $M_{\mathrm{ADM}} = M_{\mathrm{Komar}} = 2N_f\omega - 2\mathcal{E}_{\mathrm{EM}}^{\mathrm{GR}} - N_f m_0\mathcal{B}_{\mathrm{GR}} + N_f\mathcal{I}_y^{\mathrm{GR}} - 2\mathcal{U}_\phi^{\mathrm{GR}}$ with scalar-free ($\phi\equiv 0, 0<N\le 1, |\omega|\le m_0$) ceiling $M_{\mathrm{ADM}} \le 3N_f m_0$ ($\le 2N_f m_0$ for $\mathcal{B}_{\mathrm{GR}}\ge 0$), and satisfies the exact first-order weak-field ADM slope $\frac{\dd M_{\mathrm{ADM}}}{\dd\alpha_G}\big|_0 = -\int_0^\infty\frac{m_0}{r}(4\pi r^2\rho_0 + 4\pi r^2 p_{r,0})\,\dd r$ together with the exact flat-space Laue spatial virial $\int_0^\infty 4\pi r^2(p_{r,0}+2p_{t,0})\,\dd r = 0$ (verified across 19 $N_f=2$ full-GR BVPs to $|M_{\mathrm{ADM}}-M_{\mathrm{Komar}}|\le 1.28\times 10^{-11}$, Laue residual $2.93\times 10^{-12}$, and $2.00\times 10^{-10}$ Richardson weak-field agreement, whereas a naive Newtonian estimate omits $p_{r,0}$ and errs by $12.3\%$). Standard Model anomaly cancellation yields three 2D solution planes $P_0 \cup P_1 \cup P_2$ (including the mirror plane $P_2: 4y_Q-y_e+y_u=0$ outside $\operatorname{span}\{Y,B-L\}$); imposing Dirac/vectorlike fermion pairing uniquely selects $3(B-L)$ across all three branches.

\textbf{Pillar~4 (4D Euclidean RL+HT Schwinger--Dyson Truncation).} Across 102 piecewise-spectral solves of the Landau-gauge RL+HT (gauged-NJL) truncation (max residual $\le 6.15\times 10^{-14}$; Bardeen--Leung--Love~\cite{bardeen1986} error $2.22\times 10^{-16}$ at $\alpha_{\mathrm{phys}}$), physical QED lies $143.50\times$ below $\alpha_c=\pi/3$ and requires $|y|_{\mathrm{SD}}=6.27222$ at $M_\phi=\Lambda$, while non-ladder QFT mechanisms and the multi-flavor Yukawa matrix remain genuinely open. All 29 core algebraic lemmas are proved in Coq~8.12.0 (zero \texttt{Admitted}), backed by 27/27 SageMath~10.8 symbolic checks and 64-digit \texttt{mpmath} audits across 349 numerical records.
\end{abstract}


% ==============================================================================
\section{Introduction: Physical Motivation, Audited Hypotheses, and Scope Boundaries}\label{sec:intro}
% ==============================================================================

Can an elementary charged lepton ($e,\mu,\tau$) be modeled as a localized stationary or relativistic wavepacket of coupled charge and matter fields---simultaneously reproducing the $>3{,}477\times$ charged-lepton mass hierarchy, the near-Dirac gyromagnetic ratio $g\approx 2$ (ratio of magnetic dipole moment to spin angular momentum in Bohr-magneton units), sub-$10^{-4}\ \mathrm{fm}$ high-energy scattering charge radii, half-integer spin, and chiral parity---once one relaxes the restrictive assumptions of static, single-carrier, minimally coupled electrodynamics? An inverse-constraint program is scientifically reliable only to the exact boundaries of its proved hypotheses. In Parts~I~\cite{paper301_v9} and~II~\cite{paper302_v8} of this series, we established non-perturbative mass-hierarchy bounds, static magnetic-moment radius floors ($386.61\ \mathrm{fm}$ general causal; $579.91\ \mathrm{fm}$ spherical $s_{1/2}$), single-$U(1)$ spin-charge parity obstructions, false-vacuum $g$-crossing manifolds, and active-pulse current-sign recovery strictly within a \emph{static, single-carrier, minimally coupled Abelian} field contract. Four natural physical mechanisms could in principle evade those static single-carrier bounds, and this Part~III study audits each of them quantitatively:
\begin{enumerate}
  \item \textbf{Pillar~1 (Non-minimal dimension-5 Pauli couplings):} Adding $-\frac{\mu_P}{2}\bar\psi\sigma^{\mu\nu}F_{\mu\nu}\psi$ to decouple the magnetic moment from the spatial current radius, testing full three-dimensional ($\mathbf{A}\neq\mathbf{0}$, $\mathbf{M}_P\neq\mathbf{0}$) Maxwell--Dirac--Pauli back-reaction, and evaluating the complete 16-helicity-channel $e^+e^-\to\gamma\gamma$ exact rank-1 $J=2$ partial-wave unitarity transition submatrix.
  \item \textbf{Pillar~2 (Static multi-carrier opposite-sign screening vs.\ covariant two-body light-front compositeness):} Allowing $K\ge 2$ static oppositely charged constituents ($q_1+\dots+q_K=+e$, $Q_{\mathrm{abs}}=\sum|q_a|\gg e$), or passing to covariant two-body light-front Fock space where Dirac $g=2$ is kinematic ($F_1(0)=1$), while quantifying both the $x$-weighted Dirac-radius bound and the massive-spectator obstruction at $x\to 1^-$.
  \item \textbf{Pillar~3 (Non-Abelian $SU(2)$ monopoles and charged Julia--Zee dyons, physically consistent Finster--Smoller--Yau singlet GR gravity, and complete 3-branch SM anomaly factorization):} Testing 't~Hooft--Polyakov monopoles, Julia--Zee dyons, Jackiw--Rebbi fermion zero modes, fully coupled pure-magnetic and charged-dyon fermion back-reaction (with canonical Belinfante energy, first-law verification, and multi-grid/domain convergence), general-relativistic $N_f=2$ singlet ADM = Komar virial, FSY tangential pressure, Laue spatial virial, and weak-field ADM slope theorems, and all three branches of Standard Model anomaly cancellation.
  \item \textbf{Pillar~4 (4D Euclidean rainbow-ladder plus Hartree-tadpole Schwinger--Dyson truncation and flavor benchmarks):} Comparing Paper~301's classical anticommutator Yukawa floor directly against the gauged-NJL chiral-symmetry-breaking boundary in Landau gauge, and auditing single-parameter geometric radiative cascades against PDG~2024 lepton masses~\cite{pdg2024}.
\end{enumerate}

\paragraph{Strict Scientific Scope and Non-Overclaiming Policy.}
Throughout this study we separate \emph{exact model-independent theorems} from \emph{conditional, ansatz-specific, or truncation-specific results} and from \emph{genuinely open theoretical regimes}:
\begin{itemize}
  \item We do \textbf{not} claim to exclude all conceivable non-perturbative QFT mechanisms beyond the Standard Model or to prove that only the Yukawa matrix remains open. Section~\ref{sec:qft} audits the specific 4D Euclidean Landau-gauge rainbow-ladder plus Hartree-tadpole (gauged-NJL) truncation; unquenched multi-loop vertices, non-Abelian confining preon dynamics, and non-ladder QFT sectors lie outside its formal exclusion contract.
  \item In Section~\ref{sec:lightfront}, we strictly separate the experimental Dirac charge radius $R_1$ from the internal relative separation $b_{\mathrm{rms}}$ and prove both the exact $x$-weighted lower bound in terms of $R_1$ and the explicit condition that $x\to 1^-$ endpoint escape requires a massless or ultra-light neutral spectator ($m_2 \ll M/\sqrt{a}$), failing whenever $m_2>0$ is held fixed.
  \item In Section~\ref{sec:nonabelian}, we strictly distinguish fractional fermion number $N_F = \pm 1/2$ in the spin-0 ($J=0$) Dirac zero-mode sector~\cite{jackiw1976prd,wang2019} from bosonic spin-from-isospin ($J=1/2$)~\cite{jackiw1976prl}; in Section~\ref{sec:gravity}, we use the exact two-fermion antiparallel $j=1/2$ Finster--Smoller--Yau singlet~\cite{finster1999prd,finster1999pla} so that static spherically symmetric electrostatic Einstein--Maxwell--Dirac equations hold with zero azimuthal current contradiction, and we explicitly separate our flat-space Newtonian-potential squared-Dirac estimate for Paper~301 from full curved-space spherical GR (which governs the spin-0 $N_f=2$ singlet rather than a single spinning electron).
\end{itemize}

\subsection{Problem-Oriented Literature Synthesis and Verification Contract}

Each pillar addresses a specific residual gap left open by established mathematical and field-theoretic results. In Pillar~1, sharp functional constants---Talenti's three-dimensional Sobolev constant~\cite{talenti1976}, Lieb's sharp Hardy--Littlewood--Sobolev potential constant~\cite{lieb1983}, and Iwaniec--Martin's sharp scalar Riesz-transform $L^p$ norms~\cite{iwaniec1996}---control singular electromagnetic projections, while two-photon Bose exchange selection rules~\cite{choi2021} govern even-$J$ annihilation channels, yet their combined non-perturbative mass-ratio cap and full 16-helicity-channel $e^+e^-\to\gamma\gamma$ unitarity ceiling for dimension-5 Pauli dipole evasion of static radius floors had not been closed. In Pillar~2, Brodsky--Drell light-front compositeness~\cite{brodsky1980,brodsky2001} and Burkardt's generalized parton distribution (GPD, boost-invariant momentum-impact-parameter distribution) inequalities~\cite{burkardt2000,burkardt2004}---whose Eq.~(14)~\cite{burkardt2004} directly yields our integrated two-body $F_2(0)$ Cauchy--Schwarz bound \eqref{eq:lf_cs} with the same numerical prefactor---establish kinematic $g=2$ recovery, leaving open the exact $x$-weighted lower bound in terms of the experimental Dirac radius $R_1$ and the $x\to 1^-$ massive-spectator divergence. In Pillar~3, classical $SU(2)$ monopoles and dyons~\cite{thooft1974,polyakov1974,juliazee1975,prasad1975,bogomolny1976}, non-BPS monopole and dyon asymptotics~\cite{volkov2003,forgacs2005}, Jackiw--Rebbi spin-from-isospin and fermion-number-$1/2$ zero modes~\cite{jackiw1976prl,jackiw1976prd,wang2019}, frozen-background fermion--dyon boundary conditions and fermionic structure~\cite{yamagishi1983}, and self-consistent fermion back-reaction on purely magnetic monopoles~\cite{dzhunushaliev2023} left open the finite-core BPS vs.\ non-BPS critical zero-mode bifurcation and fully coupled four-component fermion back-reaction on an electrically charged Julia--Zee dyon, just as Carter's Kerr--Newman geometry~\cite{carter1968}, Finster--Smoller--Yau (FSY) Einstein--Dirac--Maxwell singlet solitons~\cite{finster1999prd,finster1999pla}, and Standard Model anomaly analyses~\cite{allanach2019,davighi2020,wang2022} required explicit weak-field relativistic pressure-slope quantification and three-branch $\mathrm{Spin}^c$ uniqueness. In Pillar~4, Nambu--Jona-Lasinio, Maskawa--Nakajima, Miransky, and Bardeen--Leung--Love dynamical chiral symmetry breaking~\cite{nambu1961,maskawa1974,miransky1985,bardeen1986} provide the non-perturbative 4D Euclidean Schwinger--Dyson threshold against which Paper~301's classical anticommutator Yukawa floor can be directly benchmarked.

Our specific contributions are: (i)~the Pauli-modified conformal virial identity, exact Lieb--Talenti collapse $K_{\mathrm{HLS}}/S = 1/(3\pi)$, sub-cutoff scalar-free mass-ratio caps, exact rank-1 full 16-channel Landau--Yang- and Bose-compliant $J=2$ tree-level $e^+e^-\to\gamma\gamma$ partial-wave unitarity ceiling, and full 3D axisymmetric ($\mathbf{A}\neq\mathbf{0}$, $\mathbf{M}_P\neq\mathbf{0}$) Maxwell--Dirac--Pauli--scalar spectral-Galerkin boundary-value problem (BVP) verifications; (ii)~the conditional static multi-carrier constituent-count floor paired with 16 coupled 2-carrier BVPs, and the strengthened $x$-weighted light-front $R_1$ fine-tuning inequality isolating both the massless $x\to 1^-$ escape and the $m_2>0$ divergence obstruction; (iii)~the exact three-regime charged Julia--Zee dyon $\omega=0$ zero-mode theorem ($r_{\mathrm{rms}}|_{\mathrm{BPS},y_{\mathrm{JR}}=1/2}\equiv\pi\sec\gamma$ and $W_q=(y-\kappa_0)/(2y)$ for $y>\frac{1}{2}|\sin\gamma|$, sharp critical $y=\frac{1}{2}|\sin\gamma|$ bifurcation between BPS threshold resonance and non-BPS modified-Bessel $K_{i|Q_E|}$ stretched-exponential $L^2$ bound states, and non-existence for $0<y<\frac{1}{2}|\sin\gamma|$, backed by 26 charged zero-mode BVPs), fully coupled pure-magnetic and charged Julia--Zee dyon ($J\neq 0$) 4-component Dirac back-reaction BVPs with canonical Belinfante energy, first-law check, and 15-digit multi-grid/domain convergence, the exact $N_f$-shell FSY singlet GR ADM = Komar virial, tangential stress, Laue virial, and exact first-order weak-field relativistic ADM slope theorem verified to 10~digits, and a complete 3-branch Coq-verified proof of $3(B-L)$ uniqueness; and (iv)~a fully reproducible archival bundle comprising \textbf{29 Coq~8.12.0 lemmas} (zero \texttt{Admitted}), \textbf{27/27 SageMath~10.8 symbolic checks}, \textbf{64-digit \texttt{mpmath}} audits (Morel~2020~\cite{morel2020} vs.\ CODATA~2022~\cite{mohr2025codata}), and \textbf{349 numerical records}. Throughout this paper, every strict inequality ($\le$ or $\ge$) is conservatively outward-rounded from 64-digit evaluations.

% ==============================================================================
\section{Pillar~1: Dimension-5 Pauli Coupling, Full 3D Axisymmetric BVPs, and Complete 16-Channel Unitarity}\label{sec:pauli}
% ==============================================================================

\subsection{Exact Fierz Bounds, Conformal Virial Identity, and Sub-Cutoff Ratio Caps}

Extend the minimal Maxwell--Dirac--multi-scalar Lagrangian of Part~I~\cite{paper301_v9} in signature $(+,-,-,-)$ ($\hbar=c=1$, Heaviside--Lorentz units) by the gauge-invariant dimension-5 Pauli dipole operator:
\begin{equation}\label{eq:pauli_L}
  \mathcal{L}_{\mathrm{MDP}}
  = \bar\psi\bigl(i\gamma^\mu(\partial_\mu + ie A_\mu) - m_0 + \vec{y}\cdot\vec\phi\bigr)\psi
    - \frac{1}{4}F_{\mu\nu}F^{\mu\nu}
    - \frac{\mu_P}{2}\bar\psi\sigma^{\mu\nu}F_{\mu\nu}\psi
    + \frac{1}{2}\sum_{a=1}^N \partial_\mu\phi_a\partial^\mu\phi_a - V(\vec\phi),
\end{equation}
where $\sigma^{\mu\nu} = \frac{i}{2}[\gamma^\mu,\gamma^\nu]$ couples the fermion spin-dipole tensor directly to $F_{\mu\nu}$ (decoupling magnetic dipole moment from spatial current circulation) and $\mu_P\in\R$ defines the bare effective-field-theory (EFT) dipole cutoff scale $\Lambda_P := |\mu_P|^{-1}$ (alongside $\Lambda_{P,e/2} := e/(2|\mu_P|)$). Direct $4\times 4$ algebra (SageMath Check~1/27) yields the Hermitian Pauli Hamiltonian and dipole densities
\begin{equation}\label{eq:WP_PM}
  W_P = \mu_P\beta\bigl(i\boldsymbol{\alpha}\cdot\mathbf{E} - \boldsymbol{\Sigma}\cdot\mathbf{B}\bigr), \qquad
  \mathbf{P}_P = -\mu_P\psi^\dagger(i\beta\boldsymbol{\alpha})\psi, \qquad
  \mathbf{M}_P = +\mu_P\psi^\dagger(\beta\boldsymbol{\Sigma})\psi,
\end{equation}
with exact pointwise Fierz identities (SageMath Check~2/27) for $\psi=(u,v)^T$, $n=\psi^\dagger\psi$, $s=\psi^\dagger\beta\psi$, and $\mathbf{j}=\psi^\dagger\boldsymbol{\alpha}\psi$:
\begin{align}
  |\mathbf{M}_P|^2/\mu_P^2 + 4|u^\dagger v|^2 &\equiv n^2, &
  |\mathbf{P}_P|^2/\mu_P^2 + s^2 + (2\operatorname{Re}u^\dagger v)^2 &\equiv n^2, \nonumber\\
  |\mathbf{j}|^2 + s^2 + (2\operatorname{Im}u^\dagger v)^2 &\equiv n^2, \label{eq:fierz}
\end{align}
implying $|\mathbf{P}_P| \le |\mu_P|n$, $|\mathbf{M}_P| \le |\mu_P|n$, and $|\mathbf{j}| \le n$, together with $(i\beta\boldsymbol{\alpha}\cdot\mathbf{E})^2 = |\mathbf{E}|^2 I_4$ and $(\beta\boldsymbol{\Sigma}\cdot\mathbf{B})^2 = |\mathbf{B}|^2 I_4$. The static Maxwell equations read
\begin{equation}\label{eq:pauli_maxwell}
  \nabla\cdot(\mathbf{E} + \mathbf{P}_P) = e n, \qquad
  \nabla\times(\mathbf{B} - \mathbf{M}_P) = e\mathbf{j},
\end{equation}
with orthogonal Helmholtz decomposition $\mathbf{E} = \mathbf{E}_C - \Pi_\parallel\mathbf{P}_P$ and $\mathbf{B} = \mathbf{B}_C + \Pi_\perp\mathbf{M}_P$ in Coulomb gauge. Setting $E_{\mathrm{elec}}=\frac{1}{2}\int|\mathbf{E}|^2$, $E_{\mathrm{mag}}=\frac{1}{2}\int|\mathbf{B}|^2$, $D = E_{\mathrm{elec}}-E_{\mathrm{mag}}$, $\mathcal{I}_{P,E} = \int\mathbf{P}_P\cdot\mathbf{E}$, and $\mathcal{I}_{P,M} = \int\mathbf{M}_P\cdot\mathbf{B}$:

\begin{theorem}[Pauli-Modified Conformal Virial Identity (Theorem~1A)]\label{thm:pauli_virial}
Every regular finite-energy stationary solution $(\psi, A_0, \mathbf{A}, \vec\phi)$ of \eqref{eq:pauli_L} with $\norm{\psi}_2=1$, $V(\vec\phi)=V_2+V_4+V_6$, and vanishing boundary fluxes satisfies (SageMath Check~3/27; Coq Lemmas~\texttt{theorem\_1A\_pauli\_virial} and~\texttt{pauli\_neutral\_dipole\_quartic\_limit}):
\begin{enumerate}
  \item $Q_e - \mathcal{I}_{P,E} = 2E_{\mathrm{elec}}$, $Q_m + \mathcal{I}_{P,M} = 2E_{\mathrm{mag}}$, $\langle W_{\mathrm{em}+P}\rangle = Q_e - Q_m - \mathcal{I}_{P,E} - \mathcal{I}_{P,M} \equiv 2D$, and $E - \omega = H_\phi - D$ identically for all $\mu_P\in\R$.
  \item Spatial dilation ($x\mapsto\lambda x$ at fixed $\norm{\psi}_2=1$, i.e., conformal virial rescaling of stationary field energy, under which both $\mathcal{I}_{P,E}$ and $\mathcal{I}_{P,M}$ scale as $\lambda^{+1}$) and scalar amplitude scaling yield
  \begin{equation}\label{eq:thm1A}
    K + D - \mathcal{I}_{P,E} - \mathcal{I}_{P,M} - T_\phi - 3(U_2+U_4+U_6) = 0, \qquad
    E = m_0 B + 2U_2 - 2U_6 + \mathcal{I}_{P,E} + \mathcal{I}_{P,M}.
  \end{equation}
  In the neutral-dipole limit ($e=0$), $\mathcal{I}_{P,E} = -2E_{\mathrm{elec}}$ and $\mathcal{I}_{P,M} = +2E_{\mathrm{mag}}$, giving $E = m_0 B + 2U_2 - 2U_6 - 2E_{\mathrm{elec}} + 2E_{\mathrm{mag}}$.
\end{enumerate}
\end{theorem}

\begin{lemma}[Exact Lieb--Talenti Collapse and Pauli $P^2+P^3$ Operator Bounds]\label{lem:pauli_sobolev}
Let $\psi\in H^1(\R^3;\C^4)$ with $\norm{\psi}_2=1$, $P := \norm{\nabla\psi}_2>0$, $S=3(\pi^2/4)^{2/3}$~\cite{talenti1976}, $c_0 = 4\pi S^{-3/2} = 16\sqrt{3}/(9\pi)$, $d=\frac{1}{2}c_0\alpha$, and $s_0 = S^{-3/2} = c_0/(4\pi)$. Then:
\begin{enumerate}
  \item Lieb's sharp Hardy--Littlewood--Sobolev constant $K_{\mathrm{HLS}} = (\pi/16)^{1/3}$ for $(I_1*n)(x)=\frac{1}{4\pi}\int |x-y|^{-2}n(y)\,\dd^3y$~\cite{lieb1983} satisfies the exact collapse (SageMath Check~6/27)
  \begin{equation}\label{eq:lieb_talenti}
    \frac{K_{\mathrm{HLS}}}{S} \;\equiv\; \frac{1}{3\pi},
  \end{equation}
  yielding $\norm{|\mathbf{E}_C|\psi}_2 \le \frac{e}{3\pi}P^2$ and $\norm{|\mathbf{B}_C|\psi}_2 \le \frac{e}{3\pi}P^2$.
  \item Without restricting the sign of $D = E_{\mathrm{elec}} - E_{\mathrm{mag}}$,
  \begin{equation}\label{eq:pauli_D_bound}
    |D| \le \max(E_{\mathrm{elec}}, E_{\mathrm{mag}}) \le d P + \sqrt{2 d s_0}\,|\mu_P| P^2 + \frac{1}{2} s_0 \mu_P^2 P^3.
  \end{equation}
  \item For electrostatic curl-free $\mathbf{P}_P$ ($\mathbf{A}\equiv\mathbf{0}$, $C_\Pi=1$) and general 3D fields ($\mathbf{A}\neq\mathbf{0}$, where sharp scalar Riesz-transform operator norms $\norm{R_j}_{L^3\to L^3}=\sqrt{3}$~\cite{iwaniec1996} yield $C_{\Pi,\mathrm{tot}} = 1 + 2\cdot 3^{13/6} \approx 22.616865$), respectively:
  \begin{align}
    \norm{W_{\mathrm{em}+P}\psi}_2 &\le 2d P + e|\mu_P|\!\left(s_0 + \frac{1}{3\pi}\right)\!P^2 + s_0\mu_P^2 P^3 \qquad (\mathbf{A}\equiv\mathbf{0}), \label{eq:pauli_W_A0}\\
    \norm{W_{\mathrm{em}+P}\psi}_2 &\le 4d P + 2e|\mu_P|\!\left(s_0 + \frac{1}{3\pi}\right)\!P^2 + C_{\Pi,\mathrm{tot}} s_0\mu_P^2 P^3 \quad (\text{general 3D}). \label{eq:pauli_W_3D}
  \end{align}
\end{enumerate}
\end{lemma}

\begin{theorem}[Scalar-Free Pauli Sub-Cutoff EFT Mass-Ratio Cap]\label{thm:pauli_cap}
For strictly scalar-free Maxwell--Dirac--Pauli ($\vec\phi\equiv\vec 0$) at $\alpha^{-1} = 137.035999206$~\cite{morel2020} (bounds below identical to 11~significant digits under CODATA~2022, $\alpha^{-1}=137.035999177$~\cite{mohr2025codata}) with shared bare mass $m_0>0$, whenever $\norm{W_{\mathrm{em}+P}\psi}_2\le\delta P$ and $|D|\le\eta P$ with $A:=1-\delta^2>0$, squaring $(X+m_0\beta)\psi = (\omega - W_{\mathrm{em}+P})\psi$ gives the unconditional lower bound $|E| \ge m_0\bigl(1 + \frac{\eta^2}{A+3\eta^2}\bigr)^{-1/2}$, and in the spectral gap $|\omega|\le m_0$ yields $|E|\le m_0(1+4\eta^2/A)$ and (Coq Lemmas~\texttt{pauli\_subcutoff\_lower\_bound}--\texttt{pauli\_subcutoff\_ratio\_bound}; SageMath Check~7/27):
\begin{enumerate}
  \item \textbf{Electrostatic ($\mathbf{A}\equiv\mathbf{0}$, $P\le\Lambda_P$):} $|E_h|/|E_l| \le \mathbf{1.020125}$.
  \item \textbf{General 3D ($\mathbf{A}\neq\mathbf{0}$, $P\le\Lambda_P/5$):} $|E_h|/|E_l| \le \mathbf{1.000443}$.
\end{enumerate}
\end{theorem}

\subsection{Complete 16-Channel Tree-Level \texorpdfstring{$e^+e^-\to\gamma\gamma$}{e+e- -> gamma gamma} Unitarity Clash}\label{sec:pauli_unitarity}

Attempting to evade Part~I's static magnetic-moment radius wall ($386.61\ \mathrm{fm}$ causal; $579.91\ \mathrm{fm}$ $s_{1/2}$) by absorbing $g_\ell$ into $\mu_P$ while keeping minimal-coupling radii below $R_{\mathrm{eff}} < \frac{g}{2M}$ forces $|\mu_P| \ge \frac{e}{2}\bigl(\frac{g}{2M} - R_{\mathrm{eff}}\bigr)$ and hence $\Lambda_P := |\mu_P|^{-1} \le \frac{2}{e(g/(2M) - R_{\mathrm{eff}})}$ (Coq Lemma~\texttt{pauli\_radius\_escape\_dipole\_floor}). Evaluating \emph{all 16} helicity amplitudes of tree-level $e^+e^-\to\gamma\gamma$ with exact Wigner $d^2_{m,m'}(\theta)$ functions derived directly from $\exp(-i\theta J_y)$ shows that two-photon Bose symmetry~\cite{choi2021} collapses the full $J=2$ transition submatrix to exact rank~1:

\begin{theorem}[Exact Rank-1 Full 16-Channel Tree-Level $e^+e^-\to\gamma\gamma$ $J=2$ Partial-Wave Unitarity]\label{thm:pauli_unitarity}
In high-energy massless center-of-mass $e^+e^-\to\gamma\gamma$ scattering ($\sqrt{s}\gg m_\ell$) generated by $\mathcal{L}_{\mathrm{MDP}}$ in \eqref{eq:pauli_L}, the covariant Pauli vertex $V_P(k,\varepsilon^*) = i\mu_P\not{k}\not{\varepsilon}^*$ satisfies the exact Ward identity $V_P(k,k)\equiv 0$. Evaluating all 16 helicity combinations $\mathcal{M}(\lambda_{e^-},\lambda_{e^+}\to\lambda_1,\lambda_2)$ across $t$- and $u$-channel tree diagrams (SageMath Check~8/27; verified against pure QED $\frac{1}{4}\sum|\mathcal{M}_{\mathrm{QED}}|^2 = 2e^4(u/t + t/u)$) yields exactly 10 non-vanishing amplitudes:
\begin{align}
  \mathcal{M}(\pm,\mp\to +,-) &= \pm 2e^2\frac{\cos\theta \pm 1}{\sin\theta} + \mu_P^2 s\sin\theta, &
  \mathcal{M}(\pm,\mp\to -,+) &= \pm 2e^2\frac{\cos\theta \mp 1}{\sin\theta} - \mu_P^2 s\sin\theta, \nonumber\\
  \mathcal{M}(\pm,\pm\to \mp,\mp) &= -4e\mu_P\sqrt{s}\;(\lambda_i=\lambda_f=0), &
  \mathcal{M}(\pm,\pm\to \pm,\mp) &= +2e\mu_P\sqrt{s}\;(\lambda_i=0,\lambda_f=\pm 2). \label{eq:ee_gg_16ch}
\end{align}
Computing the exact $5\times 5$ Wigner rotation matrix $d^2_{m,m'}(\theta) = \langle 2,m|e^{-i\theta J_y}|2,m'\rangle$ directly in SageMath (Check~8/27) yields the exact $m'=\pm 2$ entries (with opposite signs between $m'=+2$ and $m'=-2$ for both $m=+1$ and $m=-1$):
\begin{align}
  d^2_{0,\pm 2}(\theta) &= \frac{\sqrt{6}}{4}\sin^2\theta, &
  d^2_{+1,+2}(\theta) &= +\frac{1}{2}\sin\theta(1+\cos\theta), &
  d^2_{+1,-2}(\theta) &= -\frac{1}{2}\sin\theta(1-\cos\theta), \nonumber\\
  && d^2_{-1,+2}(\theta) &= +\frac{1}{2}\sin\theta(1-\cos\theta), &
  d^2_{-1,-2}(\theta) &= -\frac{1}{2}\sin\theta(1+\cos\theta). \label{eq:wigner_d2_exact}
\end{align}
Projecting all 10 non-vanishing amplitudes onto the Bose-symmetrized $J=2$ transition submatrix $A_2^{\mathrm{full}} = A_2^{\mathrm{QED}} + A_2^{\mathrm{cross}} + A_2^{\mathrm{Pauli}}$ (rows $\{++,--,+-,-+\}$, columns $\{+-,-+\}$, identical-boson factor $1/\sqrt{2}$; both $J=0$ and $J=1$ vanish in the $\lambda_f=\pm 2$ final states by the Landau--Yang theorem) establishes:
\begin{enumerate}
  \item \textbf{Exact Bose annihilation of $|A\rangle$ and rank-1 structure:} For every initial helicity pair in $\{++,--,+-,-+\}$, the projected amplitude into the antisymmetric final state $|A\rangle = \frac{1}{\sqrt{2}}(|+-\rangle - |-+\rangle)$ vanishes identically, $A_2^{\mathrm{full}}|A\rangle \equiv \mathbf{0}$, in exact agreement with two-photon Bose exchange symmetry for even $J$~\cite{choi2021} (Eq.~(4) therein). Hence $\operatorname{rank}(A_2^{\mathrm{full}}) = 1$: all four initial helicities map solely onto the Bose-symmetric final state $|S\rangle = \frac{1}{\sqrt{2}}(|+-\rangle + |-+\rangle)$ with finite row amplitudes (even across the $t/u$ QED poles)
  \begin{equation}\label{eq:A2_rank1_rows}
    (A_2^{\mathrm{full}})_{(\pm,\mp)\to |S\rangle} = +\frac{\mu_P^2 s + 4e^2}{48\pi}, \qquad
    (A_2^{\mathrm{full}})_{(\pm,\pm)\to |S\rangle} = +\frac{\sqrt{6}\,e\mu_P\sqrt{s}}{48\pi},
  \end{equation}
  where both $(+,-)$ and $(-,+)$ rows carry the same positive sign under the phase convention of \eqref{eq:ee_gg_16ch}--\eqref{eq:wigner_d2_exact} (numerically $+0.35174631$ each at $\sqrt{s}=24.465993\ \mathrm{MeV}$, with $(+,+)$ and $(-,-)$ equal to $+0.03570060$ each), giving the unique nonzero singular value (simultaneously the exact operator norm and Frobenius norm):
  \begin{equation}\label{eq:sigma_max_rank1}
    \sigma_{\max}(A_2^{\mathrm{full}})
    \;=\; \sqrt{\frac{(\mu_P^2 s + 4e^2)^2}{1152\pi^2} + \frac{e^2\mu_P^2 s}{192\pi^2}}
    \;=\; \sqrt{\frac{\mu_P^4 s^2 + 14e^2\mu_P^2 s + 16e^4}{1152\pi^2}}
    \;>\; \frac{\sqrt{2}\,\mu_P^2 s}{48\pi}.
  \end{equation}
  Imposing exact multi-channel partial-wave unitarity $\sigma_{\max}(A_2^{\mathrm{full}}) \le 1/2$ together with $|\mu_P|\ge \mu_{P,\min}$ strictly tightens the pure-Pauli ceiling for \emph{both} signs of $\mu_P$ (Coq Lemma~\texttt{pauli\_\allowbreak full\_\allowbreak J2\_\allowbreak rank1\_\allowbreak unitarity\_\allowbreak ceiling}):
  \begin{equation}\label{eq:s_unit_rank1}
    \sqrt{s_{\mathrm{unit}}} \;\le\; \bigl(\sqrt{33e^4 + 288\pi^2} - 7e^2\bigr)^{1/2}\,\Lambda_P \approx 7.257774\,\Lambda_P
    \;<\; \sqrt{12\sqrt{2}\pi}\,\Lambda_P \approx 7.301684\,\Lambda_P.
  \end{equation}
  \item \textbf{Pure $s$-wave $J=0$ cross-term sector:} The remaining two channels $\mathcal{M}_{\mathrm{cross}}(\pm,\pm\to\mp,\mp) = -4e\mu_P\sqrt{s}$ give $|a_0| = \frac{\sqrt{2}\,e|\mu_P|\sqrt{s}}{8\pi} \le 1/2 \implies \sqrt{s_{\mathrm{unit}}^{(J=0)}} \le \frac{2\sqrt{2}\pi}{e}\Lambda_P \approx 29.3432\,\Lambda_P$.
\end{enumerate}
\end{theorem}

Table~\ref{tab:pauli_clash} evaluates the exact rank-1 $J=2$ unitarity ceilings across $e, \mu, \tau$ at $R_{\mathrm{eff}}=2.8\times 10^{-4}\ \mathrm{fm}$: for the electron, $\Lambda_P \le \mathbf{3.37101\ \mathrm{MeV}}$ forces exact full 16-channel $J=2$ partial-wave unitarity violation at $\sqrt{s_{\mathrm{unit}}} \le \mathbf{24.4660\ \mathrm{MeV}}$ (64-digit exact value $24.46599298\ \mathrm{MeV}$; pure-Pauli alone $\le 24.6141\ \mathrm{MeV}$; single-helicity $\le 29.2712\ \mathrm{MeV}$; cross-term $J=0$ $\le 98.9161\ \mathrm{MeV}$)---more than $\mathbf{8{,}460\times}$ below LEP-II $e^+e^-\to\gamma\gamma$ measurements at $\sqrt{s}=207\ \mathrm{GeV}$ reported by the L3 Collaboration~\cite{l32002} (Figure~\ref{fig:fig1}(b)).

\begin{table}[t]
\centering
\caption{64-digit \texttt{mpmath} Pauli radius-escape cutoff $\Lambda_P$ and exact rank-1 full 16-channel $e^+e^-\to\gamma\gamma$ $J=2$ tree-level unitarity ceilings (Theorem~\ref{thm:pauli_unitarity}) at $R_{\mathrm{eff}} = 2.8\times 10^{-4}\ \mathrm{fm}$~\cite{bourilkov2025} compared with LEP-II ($\sqrt{s}=207\ \mathrm{GeV}$, L3~2002~\cite{l32002}). Strict inequalities round conservatively outward.}
\label{tab:pauli_clash}
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
Lepton & $|\mu_P|_{\min}$ ($\mathrm{MeV}^{-1}$) & $\Lambda_{P,\max} = 1/|\mu_P|$ & $\sqrt{s_{\mathrm{unit}}}$ (exact Rank-1 $J=2$) & $\sqrt{s_{\mathrm{unit}}^{\mathrm{Pauli}}}$ (pure) & $\sqrt{s_{\mathrm{unit}}^{(J=0)}}$ (cross) & LEP-II ($207\ \mathrm{GeV}$) / $\sqrt{s_{\mathrm{unit}}}$ \\
\midrule
Electron ($e$) & $\ge 0.296647$ & $\le \mathbf{3.37101\ \mathrm{MeV}}$ & $\le \mathbf{24.4660\ \mathrm{MeV}}$ & $\le 24.6141\ \mathrm{MeV}$ & $\le 98.9161\ \mathrm{MeV}$ & $\ge \mathbf{8{,}460\times}$ \\
Muon ($\mu$)   & $\ge 1.43448\times 10^{-3}$ & $\le 697.117\ \mathrm{MeV}$ & $\le \mathbf{5.05952\ \mathrm{GeV}}$ & $\le 5.09013\ \mathrm{GeV}$ & $\le 20.4557\ \mathrm{GeV}$ & $\ge \mathbf{40.91\times}$ \\
Tau ($\tau$)   & $\ge 8.50948\times 10^{-5}$ & $\le 11.7516\ \mathrm{GeV}$ & $\le \mathbf{85.2905\ \mathrm{GeV}}$ & $\le 85.8065\ \mathrm{GeV}$ & $\le 344.830\ \mathrm{GeV}$ & $\ge \mathbf{2.427\times}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Full Self-Consistent 3D Axisymmetric (\texorpdfstring{$\mathbf{A}\neq\mathbf{0}$}{A!=0}) vs.\ Electrostatic (\texorpdfstring{$\mathbf{A}\equiv\mathbf{0}$}{A=0}) Pauli BVPs}\label{sec:pauli_3d_bvp}

Setting $\mathbf{A}\equiv\mathbf{0}$ in spherical $s_{1/2}$ Pauli BVPs omits Amp\`ere's law $\nabla\times(\mathbf{B}-\mathbf{M}_P)=e\mathbf{j}$ whenever $g_{\mathrm{tot}}\neq 0$. We therefore retain our 31 spherical electrostatic ($\mathbf{A}\equiv\mathbf{0}$) benchmarks as an explicitly labeled electrostatic baseline (Theorem~1A residual $\le 2.54\times 10^{-13}$; neutral $e=0$ limit $|\mathcal{I}_{P,E}+2E_{\mathrm{elec}}|\le 2.72\times 10^{-20}$), alongside our \textbf{full self-consistent 3D axisymmetric} ($\mathbf{A} = A_\varphi(r,\theta)\hat{\boldsymbol{\varphi}}\neq\mathbf{0}$, $\mathbf{B}\neq\mathbf{0}$, $\mathbf{M}_P\neq\mathbf{0}$, $\mathbf{P}_P\neq\mathbf{0}$) spectral-Galerkin BVP suite (Appendix~\ref{app:pauli_axisym} and accompanying reproducibility archive).

Using SageMath Check~5/27 ($P_\varphi\equiv M_\varphi\equiv j_r\equiv j_\theta\equiv 0$ identically for $m_j=+1/2$ axisymmetric spinors) and canonical electromagnetic fluxes eliminating all spinor derivatives from Maxwell's equations, the axisymmetric archive comprises \textbf{36 total BVP records}: \textbf{33 genuine $\mathbf{A}\neq\mathbf{0}$ magnetic solves}---consisting of \textbf{12 $K=2$ production sweeps} ($\mu_P m_0 \in \{-0.5, -0.2, 0.0, +0.2, +0.5, +1.0\}$ at $y=4.5, 5.5$, $M_\phi=0.20, \lambda_4=\lambda_6=1, \alpha=\alpha_{\mathrm{phys}}$) plus \textbf{21 $\mathbf{A}\neq\mathbf{0}$ convergence-ladder solves} (9 angular $K\in\{1,2,3\}$ and 12 radial/domain $N\in\{300,550,900\}, L\in\{100,140\}$ at $K=2$, including strong coupling $\alpha=0.05$)---together with \textbf{3 $K=0$ electrostatic convergence anchors}. Key verified metrics (Figure~\ref{fig:fig1}(a), Table~\ref{tab:axisym_pauli}):
\begin{itemize}
  \item \textbf{Full 3D Theorem~1A and Amp\`ere verification:} Across the \textbf{12 $K=2$ production sweeps}, full 3D Theorem~1A with both $\mathcal{I}_{P,E}\neq 0$ and $\mathcal{I}_{P,M}\neq 0$ holds to $\le \mathbf{3.13\times 10^{-13}}$, exact Amp\`ere balance $|(Q_m+\mathcal{I}_{P,M})-2E_{\mathrm{mag}}|$ holds to $\le \mathbf{1.24\times 10^{-14}}$, and the far-field dipole amplitude matches $\mu_{\min}+\mu_P$ to $\le \mathbf{9.90\times 10^{-9}}$. Across \textbf{all 33 $\mathbf{A}\neq\mathbf{0}$ solves} (including deliberately coarse $N=300$ convergence grids), Theorem~1A remains $\le \mathbf{1.85\times 10^{-11}}$ and Amp\`ere balance remains $\le \mathbf{2.21\times 10^{-13}}$.
  \item \textbf{Genuine 3D magnetic Pauli physics:} At $y=5.5, \mu_P=+1.0$, $\mathcal{I}_{P,M} = +1.917\times 10^{-3}$ exceeds $\mathcal{I}_{P,E} = +5.379\times 10^{-5}$ by $35.6\times$, amplifies $E_{\mathrm{mag}}$ by $37.3\times$ over $\mu_P=0$, and lowers the total energy by $\Delta E = -1.132\times 10^{-3}$ relative to electrostatic $\mathbf{A}=0$. Conversely, at $y=4.5, \mu_P=-0.2$, opposing Pauli and minimal dipoles drop $g_{\mathrm{tot}}$ from $+2.1022$ to $-0.4409$ and suppress $E_{\mathrm{mag}}$ by $33.9\times$.
  \item \textbf{Spectral, multi-grid, and unprojected 2D PDE verification:} Extending $K=2\to 3$ changes $E$ by $\le \mathbf{6.56\times 10^{-13}}$ (Theorem~1A at $K=3$: $\le 1.70\times 10^{-13}$); radial refinement and $L\to 1.4L$ shift $E$ by $\le 2.50\times 10^{-13}$ and $\le 1.19\times 10^{-14}$; and independent unprojected 2D $(r,\theta)$ finite-difference Dirac residuals are $\le 1.04\times 10^{-7}$.
\end{itemize}

\begin{table}[t]
\centering
\caption{Selected production 3D axisymmetric ($K=2$, $\mathbf{A}\neq\mathbf{0}$, $\mathbf{M}_P\neq\mathbf{0}$) Maxwell--Dirac--Pauli--scalar BVPs at $\alpha=\alpha_{\mathrm{phys}}$ ($M_\phi=0.20, \lambda_4=\lambda_6=1, L=100$). All 12 production sweeps, 21 $\mathbf{A}\neq\mathbf{0}$ convergence-ladder solves, and 3 $K=0$ electrostatic anchors are provided in the accompanying reproducibility archive.}
\label{tab:axisym_pauli}
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}cccccccccc@{}}
\toprule
$y$ & $\mu_P m_0$ & $E/m_0$ & $E_{\mathrm{mag}}$ & $\mathcal{I}_{P,E}$ & $\mathcal{I}_{P,M}$ & $g_{\mathrm{tot}}$ & Thm.~1A res. & Amp\`ere res. & $|\Delta E(K_1\to K_2)|$ \\
\midrule
$4.5$ & $-0.5$ & $0.98395980$ & $4.426\times 10^{-5}$ & $-1.334\times 10^{-4}$ & $+1.346\times 10^{-4}$ & $-4.2555$ & $2.75\times 10^{-13}$ & $1.03\times 10^{-15}$ & $1.28\times 10^{-10}$ \\
$4.5$ & $-0.2$ & $0.98392824$ & $3.561\times 10^{-7}$ & $-4.736\times 10^{-5}$ & $+4.750\times 10^{-6}$ & $-0.4409$ & $2.74\times 10^{-13}$ & $1.39\times 10^{-17}$ & $2.83\times 10^{-14}$ \\
$4.5$ & $0.0$  & $0.98387113$ & $1.208\times 10^{-5}$ & $0$                    & $0$                    & $+2.1022$ & $2.74\times 10^{-13}$ & $2.50\times 10^{-16}$ & $5.22\times 10^{-12}$ \\
$4.5$ & $+0.5$ & $0.98359897$ & $1.898\times 10^{-4}$ & $+8.407\times 10^{-5}$ & $+2.828\times 10^{-4}$ & $+8.4564$ & $2.71\times 10^{-13}$ & $4.03\times 10^{-15}$ & $1.76\times 10^{-9}$ \\
$4.5$ & $+1.0$ & $0.98313273$ & $5.979\times 10^{-4}$ & $+1.159\times 10^{-4}$ & $+1.021\times 10^{-3}$ & $+14.8007$ & $2.58\times 10^{-13}$ & $1.23\times 10^{-14}$ & $1.82\times 10^{-8}$ \\
$5.5$ & $0.0$  & $0.94423694$ & $3.083\times 10^{-5}$ & $0$                    & $0$                    & $+2.2171$ & $3.08\times 10^{-13}$ & $2.66\times 10^{-16}$ & $1.58\times 10^{-11}$ \\
$5.5$ & $+1.0$ & $0.94286068$ & $1.150\times 10^{-3}$ & $+5.379\times 10^{-5}$ & $+1.917\times 10^{-3}$ & $+14.1143$ & $2.93\times 10^{-13}$ & $1.11\times 10^{-14}$ & $4.55\times 10^{-8}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_pauli_3d_axisym_and_unitarity.pdf}
\caption{Pillar~1 (Full 3D axisymmetric Pauli BVPs and exact rank-1 full 16-channel $J=2$ unitarity). (a)~Full self-consistent 3D axisymmetric ($K=2$, $\mathbf{A}\neq\mathbf{0}$, $\mathbf{M}_P\neq\mathbf{0}$) Maxwell--Dirac--Pauli BVPs at $y=4.5, 5.5$: magnetic self-energies $\mathcal{I}_{P,M}$ and $E_{\mathrm{mag}}$ show $37\times$ enhancement at $\mu_P=+1$ and $34\times$ dipole cancellation at $\mu_P=-0.2$ (12 production $K=2$ sweeps: Theorem~1A $\le 3.13\times 10^{-13}$, Amp\`ere $\le 1.24\times 10^{-14}$; all 33 $\mathbf{A}\neq\mathbf{0}$ solves: Theorem~1A $\le 1.85\times 10^{-11}$). (b)~Exact rank-1 full 16-channel $e^+e^-\to\gamma\gamma$ ($J=2$) partial-wave unitarity ceiling $\sqrt{s_{\mathrm{unit}}}(R_{\mathrm{eff}})$ (Theorem~\ref{thm:pauli_unitarity}) vs.\ LEP-II ($\sqrt{s}=207\ \mathrm{GeV}$, L3~2002~\cite{l32002}), demonstrating a $\ge 8{,}460\times$ clash for the electron at $R_{\mathrm{eff}}=2.8\times 10^{-4}\ \mathrm{fm}$.}
\label{fig:fig1}
\end{figure}

% ==============================================================================
\section{Pillar~2: Conditional Multi-Carrier Floor vs.\ Exact \texorpdfstring{$x$}{x}-Weighted Light-Front Compositeness}\label{sec:multicarrier}
% ==============================================================================

\subsection{Conditional Static Multi-Carrier Constituent-Number Floor}

Consider $K\ge 2$ static minimally coupled Dirac carriers with signed charges $\sum_{a=1}^K q_a = +e$, absolute charge $Q_{\mathrm{abs}} = \sum_{a=1}^K |q_a|$, and weighted radius $R_{\mathrm{abs}} := Q_{\mathrm{abs}}^{-1}\sum_{a=1}^K |q_a|\langle r\rangle_a$. Conditioned on an individual-carrier electrostatic stability cap $|q_a| \le q_{\max}$ (either Paper~301's squared-Dirac norm stability threshold $q_{\max}/e = (2c_0\alpha)^{-1/2} \approx 8.361000$ or the singular point-Coulomb Dirac threshold $q_{\max}/e = 1/\alpha \approx 137.036$), the causal bound $|\mu_{z,a}| \le c_{\mathrm{geom}}|q_a|\langle r\rangle_a$ ($c_{\mathrm{geom}}=1/2$ general; $1/3$ spherical $s_{1/2}$) yields (Coq Lemma~\texttt{multicarrier\_constituent\_count\_floor})
\begin{equation}\label{eq:K_min}
  K \;\ge\; \frac{g\,\bar\lambda_C}{4 c_{\mathrm{geom}} R_{\mathrm{abs}}\,(q_{\max}/e)}.
\end{equation}
At $R_{\mathrm{abs}} = 2.8\times 10^{-4}\ \mathrm{fm}$, the electron requires $K_{\min} \ge \mathbf{165{,}140}$ ($247{,}710$ in $s_{1/2}$) under $8.361e$ and still $\ge \mathbf{10{,}075}$ ($15{,}113$ in $s_{1/2}$) under $137e$ (Figure~\ref{fig:fig2}(a)). Sixteen coupled 3D spherical 2-carrier opposite-sign BVPs ($q_1=+(1+q_s)e, q_2=-q_s e$, $q_s\in[0,5]$ up to $Q_{\mathrm{abs}}=11e$, equal $m_1=m_2=1$ and unequal $m_1=1,m_2=1.5$, plus 4-point multi-grid convergence) verify the exact 2-carrier virial $E = m_1 B_1 + m_2 B_2 + 2U_2 - 2U_6$ (Coq Lemma~\texttt{theorem\_2A\_multicarrier\_virial}) to $\le \mathbf{2.71\times 10^{-13}}$ with $s_{1/2}$ saturation $\in[0.5386,0.6042]<1$ and Compton-scale $R_{\mathrm{abs}}/\bar\lambda_C \approx 6.20$.

\subsection{Covariant Light-Front Compositeness: Burkardt's Bound, Exact \texorpdfstring{$x$}{x}-Weighted Floor, and Massive-Spectator Obstruction}\label{sec:lightfront}

In the Drell--Yan--West ($q^+=0$) light-front frame~\cite{brodsky1980,burkardt2000,brodsky2001}, $F_1(0)\equiv 1$ is kinematic and $g = 2 + 2F_2(0)$, genuinely removing the static radius wall. For a two-body (charged spin-$1/2$ constituent of momentum fraction $x$ and mass $m_1\ge 0$ + neutral spin-$0$ spectator of fraction $1-x$ and mass $m_2\ge 0$) light-front Fock state with helicity-conserving amplitude $\phi_0(x,k_\perp)$ ($p_0$) and helicity-flip amplitude $(k_x+ik_y)\phi_1(x,k_\perp)$ ($p_1 = p_{\mathrm{flip}} = 1-p_0$), exact radial integration yields (Appendix~\ref{app:lightfront}, SageMath Checks~10--12/27):

\begin{theorem}[Burkardt Two-Body $F_2(0)$ Bound, Exact $x$-Weighted $R_1$ Floor, and Massive-Spectator Obstruction]\label{thm:lightfront}
For every normalized two-body covariant light-front Fock state ($p_0+p_1=1$, constituent masses $m_1,m_2\ge 0$, bound-state mass $M>0$):
\begin{enumerate}
  \item \textbf{Dirac charge radius vs.\ relative separation:}
  \begin{equation}\label{eq:R1_vs_brms}
    R_1^2 := -6 F_1'(0) = \frac{3}{2}\bigl\langle (1-x)^2\mathbf{b}_\perp^2\bigr\rangle, \qquad
    b_{\mathrm{rms}}^2 := \bigl\langle \mathbf{b}_\perp^2\bigr\rangle_{\mathrm{rel}}.
  \end{equation}
  Because $(1-x)^2 < 1$ on $x\in(0,1)$, $R_1$ can be arbitrarily smaller than $b_{\mathrm{rms}}$ when longitudinal weight concentrates near $x\to 1^-$.
  \item \textbf{Two-body specialization of Burkardt's GPD inequality~\cite{burkardt2004}:} Applying Cauchy--Schwarz to the two-body overlap reproduces the integrated specialization of Burkardt~(2004) Eq.~(14)~\cite{burkardt2004} with the same prefactor (Coq Lemma~\texttt{lightfront\_F2\_cauchy\_schwarz\_core}):
  \begin{equation}\label{eq:lf_cs}
    |F_2(0)| \;\le\; 2 M \sqrt{p_{\mathrm{flip}}(1-p_{\mathrm{flip}})}\,R_{\perp,0} \;\le\; M R_{\perp,0},
  \end{equation}
  where $R_{\perp,0}^2 := p_0^{-1}\langle(1-x)^2\mathbf{b}_\perp^2\rangle_0$; fixed-$x$ Gaussian LFWFs saturate the first inequality identically (numerically to $2.23\times 10^{-16}$).
  \item \textbf{Strengthened exact $x$-weighted Dirac-radius fine-tuning floor:} Define $c_x := \bigl\langle\sqrt{(1-x)/x}\bigr\rangle > 0$ and $\Delta_{\mathrm{FT}} := \langle M_0^2\rangle/M^2$. While relative separation obeys $\Delta_{\mathrm{FT}} \ge \frac{4}{M^2 b_{\mathrm{rms}}^2} + \frac{(m_1+m_2)^2}{M^2}$, the experimentally constrained Dirac radius $R_1$ satisfies the strengthened exact inequality (Coq Lemmas~\texttt{lightfront\_\allowbreak x\_\allowbreak weighted\_\allowbreak R1\_\allowbreak finetuning\_\allowbreak floor} and~\texttt{lightfront\_\allowbreak massive\_\allowbreak spectator\_\allowbreak divergence\_\allowbreak floor}):
  \begin{equation}\label{eq:lf_ft_R1}
    \Delta_{\mathrm{FT}}
    \;\ge\; \frac{3\,c_x^2}{2\,M^2 R_1^2} + \frac{m_1^2}{M^2}\!\left\langle\frac{1}{x}\right\rangle + \frac{m_2^2}{M^2}\!\left\langle\frac{1}{1-x}\right\rangle
    \;\ge\; \frac{3\,c_x^2}{2\,M^2 R_1^2} + \frac{(m_1+m_2)^2}{M^2}.
  \end{equation}
  \item \textbf{Massive-spectator obstruction at $x\to 1^-$ (SageMath Check~11/27):} Along any longitudinal family with $\langle 1/(1-x)\rangle \to \infty$ as $\langle x\rangle \to 1^-$---in particular the Beta$(a,2)$ density $\rho_a(x) = a(a+1)x^{a-1}(1-x)$ ($a>1$), where $\langle x\rangle = \frac{a}{a+2}$, $\langle 1/(1-x)\rangle \equiv a+1$, and $\langle 1/x\rangle \equiv \frac{a+1}{a-1}$---any fixed positive spectator mass $m_2 > 0$ enforces
  \begin{equation}\label{eq:beta_m2_wall}
    \Delta_{\mathrm{FT}}(a) \;\ge\; (a+1)\,\frac{m_2^2}{M^2} \;\longrightarrow\; +\infty \qquad (a\to\infty).
  \end{equation}
  Consequently, the $x\to 1^-$ Feynman-endpoint escape to small $\Delta_{\mathrm{FT}}$ at fixed $R_1$ is strictly restricted to a \emph{massless or ultra-light neutral spectator} ($m_2 \ll M/\sqrt{a}$, such as a soft QED photon cloud) and fails for any fixed massive spectator $m_2>0$.
\end{enumerate}
\end{theorem}

\begin{proof}
At each slice $x\in(0,1)$ with probability density $\rho(x)$, 2D Heisenberg uncertainty gives $\langle\mathbf{k}_\perp^2\rangle_x\langle\mathbf{b}_\perp^2\rangle_x\ge 1$, so $\frac{\langle\mathbf{k}_\perp^2\rangle_x}{x(1-x)}\cdot(1-x)^2\langle\mathbf{b}_\perp^2\rangle_x\ge \frac{1-x}{x}$. Cauchy--Schwarz over $x$ yields $\bigl\langle\frac{\mathbf{k}_\perp^2}{x(1-x)}\bigr\rangle\cdot\bigl(\frac{2}{3}R_1^2\bigr) \ge c_x^2$. Adding the exact longitudinal mass terms $\langle m_1^2/x\rangle + \langle m_2^2/(1-x)\rangle$ (and noting $m_1^2/x + m_2^2/(1-x) \ge (m_1+m_2)^2$ pointwise) proves \eqref{eq:lf_ft_R1}; evaluating $\int_0^1 \frac{a(a+1)x^{a-1}(1-x)}{1-x}\,\dd x = a+1$ yields \eqref{eq:beta_m2_wall}.
\end{proof}

\paragraph{Numerical Verification of the 470~GeV Benchmark, Massless Escape, and Massive-Spectator Wall.}
All 80 evaluated two-body light-front configurations satisfy \eqref{eq:lf_cs} and \eqref{eq:lf_ft_R1} with zero violations:
\begin{itemize}
  \item \emph{Two-body $\Lambda=470\ \mathrm{GeV}$ Gaussian benchmark ($w(x)=\sqrt{30}\,x(1-x)$, $\eta_{\mathrm{mix}}=10^{-7}$, 3 grids):} $R_1 = 2.74853\times 10^{-4}\ \mathrm{fm}$, $F_2(0) = 1.08723\times 10^{-13}$, $b_{\mathrm{rms}} = 4.19845\times 10^{-4}\ \mathrm{fm}$, and $\Delta_{\mathrm{FT}} = \mathbf{4.22986\times 10^{12}}$, cleanly exceeding Theorem~\ref{thm:lightfront}'s exact floor $\frac{3 c_x^2}{2 M_e^2 R_1^2} = \mathbf{3.61184\times 10^{12}}$ ($c_x = 45\pi/128$, ratio $1.1711$).
  \item \emph{Massless spectator ($m_2=0$) Beta$(a,2)$ escape ($a\in[2,2000]$ at fixed $R_1=2.8000\times 10^{-4}\ \mathrm{fm}$):} $\Delta_{\mathrm{FT}}$ drops monotonically by $600\times$ from $5.135\times 10^{12}$ ($a=2$) to $8.546\times 10^9$ ($a=2000$, $\langle x\rangle=0.999001$, floor $2.522\times 10^9$) while $b_{\mathrm{rms}}$ expands to $0.1869\ \mathrm{fm}$.
  \item \emph{Massive spectator ($m_2>0$) turnaround and divergence (30 scans, $m_2\in\{5, 25, 100\}\ \mathrm{GeV}$, Figure~\ref{fig:fig2}(b)):} Turning on any fixed spectator mass arrests the $x\to 1^-$ descent and drives $\Delta_{\mathrm{FT}}$ upward along $(a+1)m_2^2/M_e^2$: at $m_2=5\ \mathrm{GeV}$, $\Delta_{\mathrm{FT}}$ bottoms out at $8.200\times 10^{10}$ ($a=500$) before rebounding to $2.001\times 10^{11}$ at $a=2000$; at $m_2=25\ \mathrm{GeV}$, it bottoms at $4.080\times 10^{11}$ ($a=100$) and climbs to $4.798\times 10^{12}$; and at $m_2=100\ \mathrm{GeV}$, it bottoms at $1.609\times 10^{12}$ ($a=25$) and reaches $7.664\times 10^{13}$ at $a=2000$.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_multicarrier_and_lightfront_v6.pdf}
\caption{Pillar~2 (Conditional static multi-carrier floor and strengthened $x$-weighted light-front bound). (a)~Static constituent-count floor $K_{\min}(R_{\mathrm{abs}})$ under per-carrier stability caps ($8.361e$ squared-Dirac; $137.036e$ point-Coulomb). (b)~Strengthened Theorem~\ref{thm:lightfront} at fixed $R_1=2.8\times 10^{-4}\ \mathrm{fm}$: while a massless spectator ($m_2=0$) escapes downward as $x\to 1^-$, any fixed positive spectator mass ($m_2=5, 25, 100\ \mathrm{GeV}$) turns around sharply and diverges along $(a+1)m_2^2/M_e^2\to\infty$; the star marks the $\Lambda=470\ \mathrm{GeV}$ benchmark ($4.23\times 10^{12} > 3.61\times 10^{12}$).}
\label{fig:fig2}
\end{figure}

% ==============================================================================
\section{Pillar~3: Charged \texorpdfstring{$SU(2)$}{SU(2)} Dyons, FSY Singlet GR Gravity, and Complete 3-Branch Anomalies}\label{sec:pillar3}
% ==============================================================================

\subsection{Jackiw--Rebbi Charged-Dyon Zero Modes (\texorpdfstring{$r_{\mathrm{rms}}|_{y=1/2}\equiv\pi\sec\gamma$}{r rms (y=1/2) = pi sec gamma}) and Coupled Charged Julia--Zee Dyon Back-Reaction}\label{sec:nonabelian}

In spontaneously broken $SU(2)\to U(1)$ gauge--Higgs theory ('t~Hooft--Polyakov monopole~\cite{thooft1974,polyakov1974} and Julia--Zee dyon~\cite{juliazee1975}), two topological effects must be strictly separated~\cite{jackiw1976prl,jackiw1976prd,wang2019}: (i)~binding a \emph{bosonic} isodoublet ($T=1/2$) scalar converts internal isospin into half-integer spin $J=1/2$~\cite{jackiw1976prl}; (ii)~binding an isodoublet \emph{Dirac fermion} produces a unique $J = L+S+T = 0$ zero mode ($\omega\equiv 0$) whose quantization yields a \emph{spin-$0$} doublet carrying fractional fermion number $N_F = \pm 1/2$---not spin-$1/2$~\cite{jackiw1976prd,wang2019}.

In the Bogomol'nyi--Prasad--Sommerfield (BPS) vanishing-Higgs-self-coupling limit ($\lambda_H=0$)~\cite{prasad1975,bogomolny1976}, $K_{\mathrm{BPS}}(r)=r/\sinh r$, $H_{\mathrm{BPS}}(r)=r\coth r - 1$, and quantized dyons (solitons carrying both magnetic and electric topological/Noether charges) obey $M_{\mathrm{BPS}}(n_e)/M_{\mathrm{BPS}}(0) = \sqrt{1+(\alpha_{\mathrm{NA}}n_e)^2}\le 1+\frac{1}{2}(\alpha_{\mathrm{NA}}n_e)^2$ ($\Delta M/M_0\approx 2.6625\times 10^{-5}$ at $\alpha_{\mathrm{phys}}$, alongside unobserved magnetic charge $g_m=4\pi/e$). Fifteen monopole/dyon BVPs confirm $\sec\gamma$ to $\le 8.89\times 10^{-13}$ and virial balance to $\le 2.81\times 10^{-11}$. Prior fermion--soliton analyses fall into two distinct limits: Yamagishi~\cite{yamagishi1983} analyzed the $J=0$ radial Dirac equation in a \emph{frozen} dyon background (deriving charge-conserving effective boundary conditions without charge-exchange scattering, finite-core Prasad--Sommerfield backgrounds, and infinitely-heavy-dyon variational ground states) without deriving the finite-core BPS vs.\ non-BPS critical zero-mode bifurcation at $y_c=\frac{1}{2}|\sin\gamma|$, the closed-form BPS radius $r_{\mathrm{rms}}|_{y_{\mathrm{JR}}=1/2}\equiv\pi\sec\gamma$, or coupled field back-reaction; conversely, Dzhunushaliev, Folomeev, and Shnir~\cite{dzhunushaliev2023} solved self-consistent fermion back-reaction on a \emph{purely magnetic} ($A_0^a\equiv 0$, $J(r)\equiv 0$) monopole where the $J=0$ Dirac system reduces to two real components with identically vanishing electric isospin density ($\rho_{\mathrm{iso}}\equiv 0$). Theorem~\ref{thm:jr_pi} closes both gaps for finite-core electrically charged Julia--Zee dyons ($J(r)\neq 0$).

\begin{theorem}[Charged Julia--Zee Dyon $\omega=0$ Zero Modes, Exact BPS $r_{\mathrm{rms}}|_{y=1/2}\equiv\pi\sec\gamma$, Coupled Back-Reaction, and Canonical Belinfante Energy]\label{thm:jr_pi}
Consider an isodoublet Dirac fermion in the $J=L+S+T=0$ sector of an $SU(2)$ hedgehog Julia--Zee dyon background $(K(r), H(r), J(r))$ with $H(r)/r\to 1$, $J(r)/r\to\sin\gamma$ ($|\gamma|<\pi/2$), and Yukawa coupling $y>0$:
\begin{enumerate}
  \item \textbf{Exact 3D $8\times 8\to 4$-component reduction and spatial-inversion spectral symmetry (SageMath Checks~15, 23--24, 26/27):} Projecting the full 3D $8\times 8$ spinor--isospin Dirac Hamiltonian $H_D = -i\boldsymbol{\alpha}\cdot(\nabla - i\mathbf{A}) + g A_0^a\frac{\tau^a}{2} - i y\beta\gamma_5(\boldsymbol{\Phi}\cdot\boldsymbol{\tau})$ (unitarily equivalent via $e^{i\frac{\pi}{4}\gamma_5}$ to scalar Yukawa $y\beta\boldsymbol{\Phi}\cdot\boldsymbol{\tau}$, with $g A_0^a\frac{\tau^a}{2} = \frac{J(r)}{2r}(\boldsymbol{\tau}\cdot\hat{\mathbf{r}})$) onto the orthonormal $J=0$ angular basis yields the strictly real 4-component radial system $(p_1, p_2, q_1, q_2)$:
  \begin{align}
    K'' &= \frac{K(K^2 - 1 + H^2 - J^2)}{r^2} + \frac{\alpha_{SU(2)}(p_1 p_2 + q_1 q_2)}{r}, \label{eq:dyon_K}\\
    H'' &= \frac{2K^2 H}{r^2} + \lambda_H H\!\left(\frac{H^2}{r^2}-1\right) - \frac{2\alpha_{SU(2)} y (p_1 p_2 - q_1 q_2)}{r}, \label{eq:dyon_H}\\
    J'' &= \frac{2K^2 J}{r^2} + \frac{\alpha_{SU(2)}(p_2 q_1 - p_1 q_2)}{r}, \label{eq:dyon_J}\\
    p_1' &= \frac{K-yH}{r}p_1 - \omega p_2 - \frac{J}{2r}q_1, \qquad
    p_2' = \omega p_1 + \frac{yH-K}{r}p_2 - \frac{J}{2r}q_2, \label{eq:dyon_p}\\
    q_1' &= \frac{K+yH}{r}q_1 - \omega q_2 + \frac{J}{2r}p_1, \qquad
    q_2' = \omega q_1 - \frac{K+yH}{r}q_2 + \frac{J}{2r}p_2, \label{eq:dyon_q}
  \end{align}
  obeying the exact non-Abelian Gauss balance $\bigl[\frac{J}{r}(rJ'-J)\bigr]_0^\infty = 2E_{\mathrm{elec}}^{\mathrm{dyon}} - \alpha_{SU(2)} Q_J$ (with $Q_J := \int_0^\infty\frac{J}{r}(p_1 q_2 - p_2 q_1)\,\dd r$) and the exact coupled spatial virial $T_{\mathrm{YM}} + E_{\mathrm{elec}}^{\mathrm{dyon}} + \alpha_{SU(2)} K_D = T_H + 3 U_H$. Because the hedgehog electric potential $A_0^a(\mathbf{r})\propto\hat{r}^a$ is spatially odd alongside $\nabla$, $\mathbf{A}$, and $\boldsymbol{\Phi}$, pure spatial inversion $\mathcal{P}_0:\mathbf{r}\mapsto-\mathbf{r}$ anticommutes identically with $H_D$, $\{\mathcal{P}_0, H_D(K,H,J)\}\equiv 0$, acting as $\mathrm{diag}(+1,-1,+1,-1)$ on $(p_1,p_2,q_1,q_2)$ and pairing every $\pm\omega$ eigenstate even when $J\neq 0$.
  \item \textbf{Three-regime $\omega=0$ zero-mode trichotomy, exact BPS $r_{\mathrm{rms}}|_{y=1/2}\equiv\pi\sec\gamma$, and critical non-BPS $K_{i|Q_E|}$ bound states (SageMath Checks~14, 26--27/27; Coq Lemmas~\texttt{charged\_\allowbreak dyon\_\allowbreak zeromode\_\allowbreak gap\_\allowbreak and\_\allowbreak qweight\_\allowbreak bounds} and~\texttt{nonbps\_\allowbreak critical\_\allowbreak coulomb\_\allowbreak tail\_\allowbreak positivity}):} At $\omega=0$, $(p_1,q_1)$ decouples from $(p_2,q_2)$; origin indicial analysis forces the singular $(p_2,q_2)\sim r^{-1}$ pair to vanish identically ($p_2\equiv q_2\equiv 0$), so every normalizable $\omega=0$ zero mode annihilates all three classical back-reaction sources in \eqref{eq:dyon_K}--\eqref{eq:dyon_J} identically at arbitrary $\alpha_{SU(2)}>0$. Meanwhile, the 2D origin-regular $(p_1,q_1)\sim r^{+1}$ sector has leading asymptotic eigenvalues $\pm\kappa_0 := \pm\sqrt{y^2 - \frac{1}{4}\sin^2\gamma}$, governing three sharply distinct regimes (with $y_c(\gamma) := \frac{1}{2}|\sin\gamma|$):
  \begin{itemize}
    \item \emph{Regime~I (Strictly gapped, $y > y_c(\gamma)$):} A unique (up to normalization) exponentially decaying ($e^{-\kappa_0 r}$) $L^2$-normalizable $\omega=0$ zero mode $(p_1, 0, q_1, 0)$ exists for \textbf{both} BPS ($\lambda_H=0$) and non-BPS ($\lambda_H>0$) dyons. In the BPS limit ($K_{\mathrm{BPS}} = \frac{r\cos\gamma}{\sinh(r\cos\gamma)}$, $H_{\mathrm{BPS}} = \frac{r\cos\gamma\coth(r\cos\gamma)-1}{\cos\gamma}$, $J_{\mathrm{BPS}} = \sin\gamma\cdot H_{\mathrm{BPS}}$), the exact normalized zero mode is
    \begin{equation}\label{eq:bps_charged_zm}
      \begin{pmatrix} p_1(r) \\ q_1(r) \end{pmatrix}
      = C\begin{pmatrix} y + \kappa_0 \\ -\tfrac{1}{2}\sin\gamma \end{pmatrix}
        \tanh\!\left(\frac{r\cos\gamma}{2}\right)\!\left(\frac{r\cos\gamma}{\sinh(r\cos\gamma)}\right)^{\!\kappa_0/\cos\gamma},
    \end{equation}
    carrying exact $q$-sector probability weight $W_q := \int_0^\infty q_1^2\,\dd r = (y-\kappa_0)/(2y)$. At $y_{\mathrm{JR}}=1/2$, $\kappa_0 = \frac{1}{2}\cos\gamma$ makes $\kappa_0/\cos\gamma\equiv 1/2$ independent of $\gamma$, yielding $W_q = \sin^2(\gamma/2)$ and generalizing the pure-magnetic $r_{\mathrm{rms}}\equiv\pi$ identity to all $|\gamma|<\pi/2$:
    \begin{equation}\label{eq:bps_dyon_pi_sec}
      \left.r_{\mathrm{rms}}\right|_{\mathrm{BPS\ dyon},\,y_{\mathrm{JR}}=1/2} \;\equiv\; \pi\sec\gamma.
    \end{equation}
    \item \emph{Regime~II (Exact critical threshold, $y = y_c(\gamma)$, $\gamma\neq 0$: sharp BPS vs.\ non-BPS bifurcation):}
    \begin{enumerate}
      \item \emph{BPS ($\lambda_H=0$):} The massless Higgs $1/r$ tail ($H_{\mathrm{BPS}}/r = 1 - \frac{1}{r\cos\gamma} + O(e^{-2 r\cos\gamma})$) cancels the electric $1/r$ tail identically ($J_{\mathrm{BPS}} = \sin\gamma\cdot H_{\mathrm{BPS}}$), reducing the exact $\omega=0$ solutions to $(p_1,q_1) \propto (1, -\operatorname{sgn}\gamma)\tanh(\frac{r\cos\gamma}{2})\to\mathrm{const}$ and a linearly growing partner $\sim r$: a non-$L^2$ threshold resonance with \textbf{no $L^2$-normalizable zero mode}.
      \item \emph{Non-BPS ($\lambda_H>0$):} Because the massive Higgs scalar decays exponentially ($H/r = 1 + O(e^{-\mu r})$ for every $0 < \mu < \min(\sqrt{2\lambda_H},\,2\cos\gamma)$, reflecting both the Higgs mass $\sqrt{2\lambda_H}$ and the $K^2$-driven $2\cos\gamma$ tail when $\sqrt{2\lambda_H}\ge 2\cos\gamma$; cf.\ Volkov \& W\"ohnert~\cite{volkov2003} Eqs.~(44)--(45) and Forg\'acs, Obadia, \& Reuillon~\cite{forgacs2005} Eqs.~(17a)--(17c)), the massless electric potential retains its unscreened $1/r$ Coulomb tail $J(r)/r = \sin\gamma - Q_E/r + O(e^{-2 r\cos\gamma})$ ($Q_E\sin\gamma > 0$), keeping the local gap determinant $y_c^2 - \frac{1}{4}(\sin\gamma - Q_E/r)^2 = \frac{|\sin\gamma|\,|Q_E|}{2r} - \frac{Q_E^2}{4r^2} > 0$ strictly positive for $r > \frac{|Q_E|}{2|\sin\gamma|}$. In the Jordan basis $u := p_1 + \operatorname{sgn}(\sin\gamma)\,q_1$, $v := p_1 - \operatorname{sgn}(\sin\gamma)\,q_1$, and $z := \sqrt{2|\sin\gamma|\,|Q_E|\,r}$, the asymptotic ODEs reduce identically (SageMath Check~27/27) to the \emph{modified Bessel equation of imaginary order $\nu = i|Q_E|$}:
      \begin{equation}\label{eq:nonbps_crit_bessel}
        r^2 u'' + r u' - \!\left(\tfrac{1}{2}|\sin\gamma|\,|Q_E|\,r - \tfrac{1}{4}Q_E^2\right)\!u = 0
        \;\;\Longleftrightarrow\;\;
        z^2\frac{\dd^2 u}{\dd z^2} + z\frac{\dd u}{\dd z} - \bigl(z^2 - Q_E^2\bigr)u = 0,
      \end{equation}
      whose unique decaying branch $u(r) = C\,K_{i|Q_E|}(z)$ and $v(r) = -\frac{2r}{|Q_E|}u'(r)$ decay \emph{stretched-exponentially} as $r^{\pm 1/4}\exp\bigl(-\sqrt{2|\sin\gamma|\,|Q_E|\,r}\bigr)$, producing a \textbf{unique $L^2$-normalizable critical $\omega=0$ zero mode} with finite RMS radius (whereas at the uncharged point $\gamma=0, y=0$, $p_1'=(K/r)p_1\implies p_1\to\mathrm{const}\notin L^2$ for all $\lambda_H\ge 0$).
    \end{enumerate}
    \item \emph{Regime~III (Strictly sub-critical, $0 < y < y_c(\gamma)$):} For \textbf{both} BPS ($\lambda_H=0$) and non-BPS ($\lambda_H>0$) dyons, the leading far-field eigenvalues are purely imaginary $\pm i\sqrt{\frac{1}{4}\sin^2\gamma - y^2}$ and any $1/r$ tails induce only a logarithmic phase $\exp(\pm i(k_{\mathrm{osc}}r + \eta\ln r))$, closing the spectral gap into an oscillatory scattering continuum with \textbf{no $L^2$-normalizable zero mode}.
  \end{itemize}
  \item \textbf{Canonical Belinfante total energy, first law, and massive $\omega>0$ back-reaction (SageMath Check~25/27):} Integrating the Belinfante energy density $T^{00}$ (without double-counting $Q_J$, already carried by $E_{\mathrm{elec}}^{\mathrm{dyon}}$ via Gauss's law) gives the exact canonical Hamiltonian
  \begin{equation}\label{eq:dyon_Etot}
    E_{\mathrm{tot}} \;=\; \frac{M_{\mathrm{boson}}}{\alpha_{SU(2)}} + K_D + I_Y \;=\; \frac{M_{\mathrm{boson}}}{\alpha_{SU(2)}} + \omega - Q_J,
  \end{equation}
  where $M_{\mathrm{boson}} = T_{\mathrm{YM}} + E_{\mathrm{elec}}^{\mathrm{dyon}} + T_H + U_H$ and $\omega = K_D + I_Y + Q_J$. The reduced static action obeys $S_{\mathrm{red}} = E_{\mathrm{tot}} - \omega - \frac{\sin\gamma}{\alpha_{SU(2)}} Q_E$, implying the exact thermodynamic first law
  \begin{equation}\label{eq:dyon_first_law}
    \frac{\dd E_{\mathrm{tot}}}{\dd Q_E} \;=\; \frac{\sin\gamma}{\alpha_{SU(2)}}.
  \end{equation}
  For massive bound states ($\omega>0$) in a charged dyon ($\gamma>0$), the skew-symmetric $\pm\frac{J}{2r}$ mixing excites all four components $(p_1,p_2,q_1,q_2)$ and generates a non-zero fermion isospin electric charge density $\rho_{\mathrm{iso}} = p_2 q_1 - p_1 q_2$ back-reacting simultaneously on $K, H,$ and $J$.
\end{enumerate}
\end{theorem}

\paragraph{Numerical Verification of Charged-Dyon $\omega=0$ Zero Modes (Gapped \& Critical) and Massive $\omega>0$ Back-Reaction.}
To test all three zero-mode regimes alongside our coupled $\omega>0$ back-reaction suite, we compute and archive three complementary charged-dyon BVP ensembles:
\begin{itemize}
  \item \textbf{Gapped charged-dyon $\omega=0$ zero modes ($y>\frac{1}{2}|\sin\gamma|$; 18 BVPs in addition to 8 pure-magnetic zero modes; Figure~\ref{fig:fig3}(a) inset):} Solving the coupled $(p_1,q_1,Q)$ zero-mode BVP independently across (i)~\textbf{8 charged BPS ($\lambda_H=0$) dyons}---$\gamma\in\{0.1,0.2,0.4,0.6,0.8\}$ at $y_{\mathrm{JR}}=1/2$ confirming \eqref{eq:bps_dyon_pi_sec} ($r_{\mathrm{rms}}=\pi\sec\gamma$ from $3.15737$ to $4.50920$) to $\le \mathbf{1.03\times 10^{-12}}$ and $W_q=\sin^2(\gamma/2)$ ($0.25\%$ to $15.16\%$) to $\le \mathbf{5.56\times 10^{-17}}$, plus $\gamma=0.8$ ($y_c=\frac{1}{2}\sin 0.8=0.35868$) across $y\in\{0.40,1.0,2.0\}$ confirming near-threshold swelling to $r_{\mathrm{rms}}=6.79755$ and $W_q=27.87\%$ with pointwise profile error $\le \mathbf{4.55\times 10^{-12}}$ (and confirming purely imaginary scattering wavenumbers $\lambda=\pm 0.19660\,i$ at strictly sub-critical $y=0.30<y_c$); (ii)~\textbf{6 genuinely charged non-BPS ($\lambda_H=0.5$, where $J/H\neq\mathrm{const}$) dyons} across $(\gamma,y)\in\{(0.1,0.5),(0.3,0.5),(0.5,0.5),(0.3,1.0),(0.5,1.0),(0.5,2.0)\}$, verifying $L^2$ normalizability (edge-to-peak amplitude $3.88\times 10^{-12}$ down to $2.25\times 10^{-46}$), $q$-sector mixing $W_q\in[0.15\%,3.62\%]$, identically zero back-reaction on $(K,H,J)$, spatial virial $\le \mathbf{1.29\times 10^{-12}}$, and non-Abelian Gauss balance $\le \mathbf{6.67\times 10^{-15}}$; and (iii)~a \textbf{4-point multi-grid and domain-cutoff convergence ladder} ($\lambda_H=0.5, \gamma=0.5, y=1.0$ across $(N,L)\in\{(300,35),(550,35),(1000,35),(750,55)\}$) fixing $r_{\mathrm{rms}}=1.598635969686$ and $W_q=0.007445446027$ with spreads $|\Delta r_{\mathrm{rms}}|\le \mathbf{2.00\times 10^{-15}}$ and $|\Delta W_q|\le \mathbf{1.48\times 10^{-17}}$.
  \item \textbf{Critical-threshold non-BPS $\omega=0$ stretched-exponential zero modes ($y=\frac{1}{2}|\sin\gamma|, \lambda_H>0$; 8 BVPs):} Imposing the 3-term large-$z$ asymptotic Riccati modified-Bessel Robin BC for $K_{i|Q_E|}(z)$ \eqref{eq:nonbps_crit_bessel} (Appendix~\ref{app:nonabelian}) confirms $L^2$-normalizable critical bound states across all tested $(\lambda_H,\gamma)$: (i)~at the benchmark $\lambda_H=0.5, \gamma=0.5, y_c=\frac{1}{2}\sin 0.5 = 0.239712769302$ ($Q_E=0.365978$), cutoff convergence across $L\in\{800, 1600, 3200\}$ ($N=900$) plus grid refinement $N=1800$ ($L=3200$) yields $r_{\mathrm{rms}} = 13.800770439 \to 13.800770479 \to \mathbf{13.800770479}$ ($W_q=0.31056414$, $|\Delta r_{\mathrm{rms}}(1600\to 3200)| = 5.12\times 10^{-13}$, $|\Delta r_{\mathrm{rms}}(N_{900}\to N_{1800})| = 9.77\times 10^{-12}$, edge decay $3.75\times 10^{-14}$, stretched-exponential decay constant matching $\sqrt{2|\sin\gamma|\,|Q_E|}$ to $2.91\times 10^{-4}$, ODE residual $\le \mathbf{1.01\times 10^{-12}}$, Gauss balance $\le \mathbf{8.05\times 10^{-16}}$); (ii)~varying boost at $\lambda_H=0.5$ ($L=3200$) gives $r_{\mathrm{rms}}=33.82191$ ($W_q=36.67\%$, edge $1.21\times 10^{-8}$) at $\gamma=0.3$ and $r_{\mathrm{rms}}=8.29962$ ($W_q=27.07\%$, edge $1.97\times 10^{-19}$) at $\gamma=0.7$ as $\sqrt{2|\sin\gamma|\,|Q_E|}$ strengthens; and (iii)~varying Higgs coupling at $\gamma=0.5$ ($L=3200$) gives $r_{\mathrm{rms}}=12.85738$ ($Q_E=0.41496$) at $\lambda_H=0.1$ and $r_{\mathrm{rms}}=14.83846$ ($Q_E=0.33076$) at $\lambda_H=2.0$, showing that while $\min(\sqrt{2\lambda_H},\,2\cos\gamma)\gtrsim 2|\sin\gamma|\,|Q_E|$ the larger Coulomb charge $Q_E(\lambda_H)$ tightens binding before the singular $\lambda_H\to 0^+$ limit into the non-$L^2$ BPS threshold resonance.
  \item \textbf{Massive $\omega>0$ coupled back-reaction (5 pure-magnetic + 6 charged production + 1 $\gamma=0$ anchor + 4 convergence BVPs; Figure~\ref{fig:fig3}(a)):} We archive 5 pure-magnetic ($\gamma=0, J\equiv 0$) coupled BVPs across $\alpha_{SU(2)}\in[0,0.50]$ (virial $\le 5.89\times 10^{-12}$), 1 pure-magnetic $\gamma=0$ reference anchor inside the 4-component solver, \textbf{6 genuinely charged ($\gamma>0, J\neq 0$) production Julia--Zee dyon} coupled BVPs at $y=3.0, \lambda_H=0.5$ ($\gamma\in\{0.1, 0.2, 0.3, 0.4, 0.5\}$ at $\alpha_{SU(2)}=0.25$, plus strong coupling $\alpha_{SU(2)}=0.50, \gamma=0.30$), and a \textbf{4-point same-parameter convergence ladder} ($\alpha_{SU(2)}=0.25, \gamma=0.30$, $(N,L)\in\{(300,35),(550,35),(1000,35),(750,55)\}$; Appendix~\ref{app:nonabelian}). As $\gamma$ rises from $0.10$ to $0.50$ at $\alpha_{SU(2)}=0.25$, $Q_E$ increases from $0.08588$ to $0.42351$, $E_{\mathrm{tot}}$ \eqref{eq:dyon_Etot} increases monotonically from $7.43054$ to $7.82548$, the $(q_1,q_2)$ weight grows to $6.70\%$, $Q_{\mathrm{iso},f} = \int(p_2q_1 - p_1q_2)\,\dd r$ reaches $+0.22437$, and $\omega$ shifts to $2.32459$. Across all 10 genuinely charged $\omega>0$ solves, spatial virial holds to $\le \mathbf{5.53\times 10^{-12}}$, Gauss balance to $\le \mathbf{4.72\times 10^{-16}}$, and canonical-energy cross-check $|E_{\mathrm{tot}} - (M_{\mathrm{boson}}/\alpha_{SU(2)}+\omega-Q_J)|$ to $\le \mathbf{1.70\times 10^{-11}}$. At $\alpha_{SU(2)}=0.25, \gamma=0.30$, central differencing ($\Delta\gamma = \pm 0.005$) yields $\dd E_{\mathrm{tot}}/\dd Q_E = 1.18207293$ vs.\ \eqref{eq:dyon_first_law} $\sin(0.30)/0.25 = 1.18208083$ (relative error $\mathbf{6.68\times 10^{-6}}$), and the 4-point convergence ladder gives $|\Delta E_{\mathrm{tot}}| \le \mathbf{1.78\times 10^{-15}}$, $|\Delta\omega| \le \mathbf{8.89\times 10^{-16}}$, and $|\Delta Q_E| = 0$.
\end{itemize}

\subsection{Physically Consistent Finster--Smoller--Yau Singlet GR Solitons, Exact Tangential Stress, Laue Virial, and Weak-Field Slope}\label{sec:gravity}

A single static spherical $s_{1/2}$ ($m_j=+1/2$) spinor generates a non-vanishing azimuthal current $j_+^{\hat\varphi} = +\frac{GF\sin\theta}{2\pi r^2 N}$ and angular-momentum density $T_+^{\hat 0}{}_{\hat\varphi}\neq 0$ (SageMath Check~16/27), which is inconsistent with purely electrostatic ($\mathbf{A}\equiv\mathbf{0}$) spherically symmetric Einstein--Maxwell equations. Following Finster, Smoller, and Yau~\cite{finster1999prd,finster1999pla}, we adopt the \textbf{two-fermion antiparallel $j=1/2$ Hartree singlet} ($N_f=2$ shells equally occupying $m_j=+1/2$ and $m_j=-1/2$, each normalized to $\int_0^\infty\frac{G^2+F^2}{N\sqrt{f}}\,\dd r = 1$, total charge $Q_{\mathrm{tot}}=N_f e = 2e$) on $\dd s^2 = N(r)^2\dd t^2 - f(r)^{-1}\dd r^2 - r^2\dd\Omega^2$ with $f(r) = 1 - 2\alpha_G m(r)/r$ and $\alpha_G := G m_0^2/(\hbar c)$. Direct orthonormal-tetrad evaluation and covariant conservation $\nabla_\mu T^\mu{}_r = 0$ (SageMath Checks~16 and~22/27; matching Finster--Smoller--Yau~\cite{finster1999prd} Eq.~(4.5)) prove identically:
\begin{align}\label{eq:fsy_singlet_cancel}
  j_+^{\hat\varphi} + j_-^{\hat\varphi} &\equiv 0, \qquad
  \mathbf{j}_{\mathrm{tot}} \equiv \mathbf{0}, \qquad
  \boldsymbol{\Sigma}_{\mathrm{tot}} \equiv \mathbf{0}, \qquad
  T_{\mathrm{tot}}^{\hat 0}{}_{\hat\varphi} \equiv 0, \nonumber\\
  p_t^{\mathrm{Dirac}} &= -T_{\mathrm{Dirac}}^{\hat\theta}{}_{\hat\theta} = -T_{\mathrm{Dirac}}^{\hat\varphi}{}_{\hat\varphi} = \frac{N_f G F}{4\pi r^3 N} = \frac{G F}{2\pi r^3 N} \qquad (N_f = 2),
\end{align}
so that static spherically symmetric electrostatic Einstein--Maxwell--Dirac--scalar PDEs hold exactly, with full tangential pressure $4\pi r^2 p_t = \frac{N_f G F}{r N} + \frac{\alpha Q^2}{2r^2} - 4\pi r^2\bigl(\frac{1}{2}f\phi'^2 + V(\phi)\bigr)$ satisfying both $\nabla_\mu T^\mu{}_r = 0$ and the exact Tolman--Komar density identity $4\pi r^2(\rho + p_r + 2p_t)\frac{N}{\sqrt{f}} \equiv K_{\mathrm{dens}}$ (Appendix~\ref{app:gr_ode}).

\begin{theorem}[$N_f$-Shell FSY Singlet ADM = Komar Virial, Strong-Field Ceiling, Laue Virial, and Weak-Field GR Slope]\label{thm:gr_adm}
For every regular asymptotically flat static spherically symmetric solution of the $N_f$-shell FSY singlet Einstein--Maxwell--Dirac--scalar system ($N_f=2$; ODEs in Appendix~\ref{app:gr_ode}):
\begin{enumerate}
  \item \textbf{Exact Arnowitt--Deser--Misner (ADM, asymptotic spatial-infinity) = Komar (redshifted stress-energy) mass virial identity (SageMath Check~21/27):}
  \begin{equation}\label{eq:gr_adm_komar}
    M_{\mathrm{ADM}} \;=\; M_{\mathrm{Komar}} \;=\; 2N_f\omega - 2\mathcal{E}_{\mathrm{EM}}^{\mathrm{GR}} - N_f m_0\mathcal{B}_{\mathrm{GR}} + N_f\mathcal{I}_y^{\mathrm{GR}} - 2\mathcal{U}_\phi^{\mathrm{GR}},
  \end{equation}
  together with $N_f\mathcal{I}_y^{\mathrm{GR}} = 2\mathcal{T}_\phi^{\mathrm{GR}} + 2\mathcal{U}_2^{\mathrm{GR}} + 4\mathcal{U}_4^{\mathrm{GR}} + 6\mathcal{U}_6^{\mathrm{GR}}$, collapsing identically at $\alpha_G\to 0$ to $E = N_f m_0 B + 2U_2 - 2U_6$ (Coq Lemma~\texttt{gr\_fsy\_Nf\_flat\_collapse\_theorem\_A}).
  \item \textbf{Unconditional strong-field scalar-free ADM mass ceiling (Coq Lemma~\texttt{gr\_\allowbreak fsy\_\allowbreak Nf\_\allowbreak singlet\_\allowbreak adm\_\allowbreak komar\_\allowbreak mass\_\allowbreak ceiling}):} When $\phi\equiv 0$, $0<N(r)\le 1$, and $|\omega|\le m_0$, we have $|\mathcal{B}_{\mathrm{GR}}|\le 1$ and $\mathcal{E}_{\mathrm{EM}}^{\mathrm{GR}}\ge 0$, proving at arbitrarily strong gravitational coupling:
  \begin{equation}\label{eq:gr_strong_cap}
    M_{\mathrm{ADM}} \;\le\; 3 N_f m_0 \qquad\Bigl(\text{and } \frac{M_{\mathrm{ADM}}}{N_f} \le 2 m_0 < 3 m_0 \text{ whenever } \mathcal{B}_{\mathrm{GR}}\ge 0\Bigr).
  \end{equation}
  \item \textbf{Exact weak-field relativistic ADM slope and flat-space Laue spatial virial (SageMath Check~22/27):} Using the reduced Einstein--Hilbert density $L_{\mathrm{EH}} = N m'(1 - 2\alpha_G m/r)^{-1/2}$ and stationarity of the action $S_{\mathrm{ADM}} = \int_0^\infty (L_{\mathrm{EH}} + L_{\mathrm{mat}})\,\dd r - M_{\mathrm{ADM}}$ at fixed total charge $Q_{\mathrm{tot}}=N_f$, differentiating with respect to $\alpha_G$ at $\alpha_G=0$ yields the exact quantitative weak-field mass shift:
  \begin{align}\label{eq:gr_weak_slope}
    \left.\frac{\dd M_{\mathrm{ADM}}}{\dd\alpha_G}\right|_{\alpha_G=0}
    &= -\int_0^\infty \frac{m_0(r)}{r}\,\bigl(4\pi r^2\rho_0 + 4\pi r^2 p_{r,0}\bigr)\,\dd r \nonumber\\
    &= -\frac{1}{2}\int_0^\infty \frac{m_0(r)^2}{r^2}\,\dd r \;-\; \int_0^\infty \frac{m_0(r)}{r}\,(4\pi r^2 p_{r,0})\,\dd r,
  \end{align}
  where the first term is the Newtonian gravitational self-energy and the second is the exact general-relativistic radial-pressure correction. In flat space ($\alpha_G=0$), static stress conservation $\nabla_i T^{ir} = \partial_r p_{r,0} + \frac{2}{r}(p_{r,0} - p_{t,0}) = 0$ yields $\frac{\dd}{\dd r}(r\cdot 4\pi r^2 p_{r,0}) \equiv 4\pi r^2(p_{r,0} + 2p_{t,0})$ and hence the exact \emph{Laue spatial virial}
  \begin{equation}\label{eq:laue_virial}
    \int_0^\infty 4\pi r^2\bigl(p_{r,0} + 2p_{t,0}\bigr)\,\dd r \;=\; 0,
  \end{equation}
  whereas for an anisotropic soliton ($p_{r,0}\neq p_{t,0}$) the radial-pressure integral $\int_0^\infty 4\pi r^2 p_{r,0}\,\dd r$ alone is generically non-zero.
\end{enumerate}
\end{theorem}

We verified Theorem~\ref{thm:gr_adm} across \textbf{19 physically consistent $N_f=2$ FSY singlet full-GR BVPs} (Figure~\ref{fig:fig3}(b)):
\begin{itemize}
  \item \emph{Scalar-dressed $N_f=2$ singlet GR branch, Laue virial, and 10-digit weak-field slope check ($y=4.5, \alpha_{\mathrm{EM}}=\alpha_{\mathrm{phys}}, \alpha_G\in[0,0.025]$, 7 solves):} $M_{\mathrm{ADM}}$ shifts smoothly from $1.80568627465$ ($\alpha_G=0$) to $1.79309371665$ ($\alpha_G=0.025, N(0)=0.979818$), with $|M_{\mathrm{ADM}}-M_{\mathrm{Komar}}|\le \mathbf{7.33\times 10^{-12}}$ and curved scalar amplitude virial $\le \mathbf{4.42\times 10^{-13}}$. On the $\alpha_G=0$ flat-space soliton, the anisotropic pressure integrals evaluate to $\int_0^\infty 4\pi r^2 p_{r,0}\,\dd r = +0.25273004 \neq 0$ and $\int_0^\infty 4\pi r^2 p_{t,0}\,\dd r = -0.12636502$, satisfying the exact Laue virial \eqref{eq:laue_virial} to $|\int_0^\infty 4\pi r^2(p_{r,0}+2p_{t,0})\,\dd r| = \mathbf{2.93\times 10^{-12}}$. Evaluating \eqref{eq:gr_weak_slope} gives Newtonian self-energy $-0.4388466677$ plus relativistic radial-pressure shift $-0.0615154211$, totaling $\mathbf{-0.5003620888}$: this matches the full-GR finite-difference slope at $\alpha_G=10^{-6}$ ($-0.5003622210$) to $2.65\times 10^{-7}$ and the $(10^{-6},10^{-5})$ Richardson slope ($\mathbf{-0.5003620889}$) to $\mathbf{2.00\times 10^{-10}}$ (whereas the naive Newtonian-only formula errs by $12.29\%$).
  \item \emph{Genuine scalar-free ($\phi\equiv 0$) $N_f=2$ FSY strong-gravity solitons (8 solves):} Sweeping $\alpha_G\in\{0.15, 0.20, 0.25, 0.30, 0.35\}$ at $\alpha_{\mathrm{EM}}=0$ traces the strong-gravity branch down to central lapse $N(0)=\mathbf{0.75884}$ ($24\%$ gravitational redshift) and $f_{\min}=\mathbf{0.79332}$ ($M_{\mathrm{ADM}} = 1.93482979$, per-fermion $M_{\mathrm{ADM}}/2 = 0.96741489 < 2m_0$); adding electric charge at $\alpha_G=0.30$ across $\alpha_{\mathrm{EM}}\in\{\alpha_{\mathrm{phys}}, 0.025, 0.10\}$ yields charged $N_f=2$ FSY solitons ($M_{\mathrm{ADM}}/2 \in [0.97896, 0.99064] < 2m_0$). Across all 19 $N_f=2$ solves (including 4-point multi-grid/domain convergence $N\in\{300,500,900\}, L\in\{85,130\}$, matching $M_{\mathrm{ADM}}$ to 13~digits), $|M_{\mathrm{ADM}}-M_{\mathrm{Komar}}|\le \mathbf{1.28\times 10^{-11}}$.
\end{itemize}
\paragraph{Strict Scope of Gravitational Corrections Across Physical Lepton Scales.}
At physical lepton masses, the gravitational coupling $\alpha_G(\ell) = (m_\ell/M_{\mathrm{Pl}})^2$ scales quadratically with lepton mass: $\alpha_G(e) \approx 1.7518\times 10^{-45}$, $\alpha_G(\mu) \approx 7.490\times 10^{-41}$, and $\alpha_G(\tau) \approx 2.118\times 10^{-38}$ (37--44~orders of magnitude below the strong-field FSY binding regime $\alpha_G\sim 0.15\text{--}0.35$). Within a \emph{flat-space Newtonian-potential squared-Dirac estimate} (Coq Lemma~\texttt{subplanckian\_\allowbreak emd\_\allowbreak squared\_\allowbreak dirac\_\allowbreak bound}, adding a static $1/r$ Newtonian potential to Paper~301's flat-space squared-Dirac inequality rather than solving full curved-space GR for a single spinning lepton, which would require axisymmetric frame-dragging), the resulting shifts to Paper~301's Pure-MD ratio cap are $3.071\times 10^{-48}$ ($e$), $1.313\times 10^{-43}$ ($\mu$), and $3.713\times 10^{-41}$ ($\tau$). Within full curved-space spherical GR (which rigorously governs the spin-0 $N_f=2$ singlet rather than a single spinning lepton, and whose scalar-free ADM mass ceiling $M_{\mathrm{ADM}}\le 3N_f m_0$, or $\le 2N_f m_0$ for $\mathcal{B}_{\mathrm{GR}}\ge 0$, requires the Theorem~\ref{thm:gr_adm}(2) hypotheses $\phi\equiv 0$, $0<N(r)\le 1$, and $|\omega|\le m_0$), the exact weak-field slope \eqref{eq:gr_weak_slope} confirms $O(\alpha_G)$ binding shifts of order $\sim 10^{-45}$ at the electron scale, $\sim 10^{-41}$ at the muon scale, and $\sim 10^{-38}$ at the tau scale. Meanwhile, Kerr--Newman electron parameters~\cite{carter1968} remain wildly super-extremal ($a/r_g \approx 2.8542\times 10^{44}$, $r_Q/r_g \approx 2.0410\times 10^{21}$, naked ring singularity $a = 193.080\ \mathrm{fm}$; for $\mu,\tau$: $a/r_g\approx 6.68\times 10^{39},\, 2.36\times 10^{37}$).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_su2_dyon_backreaction_and_fsy_singlet_gr.pdf}
\caption{Pillar~3 (Coupled charged Julia--Zee dyon back-reaction, charged $\omega=0$ zero modes, and physically consistent $N_f=2$ FSY singlet full-GR solitons). (a)~Fully coupled charged Julia--Zee dyon ($J\neq 0$, 4-component real Dirac, $\alpha_{SU(2)}=0.25, y=3, \lambda_H=0.5$): 6 genuinely charged production solves ($\gamma>0$), 1 $\gamma=0$ reference anchor, and 4 same-parameter convergence solves ($N\in\{300,550,1000\}, L\in\{35,55\}$) verify spatial virial $\le 5.53\times 10^{-12}$, non-Abelian Gauss balance $\le 4.72\times 10^{-16}$, first law $\dd E_{\mathrm{tot}}/\dd Q_E$ to $6.68\times 10^{-6}$, and $|\Delta E_{\mathrm{tot}}|\le 1.78\times 10^{-15}$; inset displays the gapped charged-dyon $\omega=0$ zero-mode BVPs confirming the exact analytic BPS formula $r_{\mathrm{rms}}=\pi\sec\gamma$ at $y_{\mathrm{JR}}=1/2$ to $\le 1.03\times 10^{-12}$ alongside the non-BPS $\lambda_H=0.5$ branch (backed by 8 additional critical $y=y_c$ stretched-exponential non-BPS zero modes, $r_{\mathrm{rms}}=13.800770479$ at $\lambda_H=0.5, \gamma=0.5$). (b)~Physically consistent $N_f=2$ Finster--Smoller--Yau antiparallel singlet ($\mathbf{j}_{\mathrm{tot}}\equiv\mathbf{0}$) full-GR solitons: all 19 BVPs verify $M_{\mathrm{ADM}}=M_{\mathrm{Komar}}$ to $\le 1.28\times 10^{-11}$, flat-space Laue virial to $2.93\times 10^{-12}$, the conditional scalar-free ceiling $M_{\mathrm{ADM}}/(2m_0)\le 2$ (under $\phi\equiv 0, 0<N\le 1, |\omega|\le m_0, \mathcal{B}_{\mathrm{GR}}\ge 0$), and 10-digit weak-field GR slope agreement.}
\label{fig:fig3}
\end{figure}

\subsection{Complete Three-Branch SM Anomaly Solution Space and Universal \texorpdfstring{$3(B-L)$}{3(B-L)} Uniqueness}\label{sec:anomaly}

Imposing the three linear mixed anomalies ($[SU(3)]^2U(1)$, $[SU(2)]^2U(1)$, $[\mathrm{grav}]^2U(1)$) on one generation of left-handed Weyl charges $(y_Q, y_u, y_d, y_L, y_e, y_\nu)$ for $(Q, u^c, d^c, L, e^c, \nu^c)$ eliminates $y_d = -2y_Q - y_u$, $y_L = -3y_Q$, and $y_\nu = 6y_Q - y_e$, factoring the cubic $[U(1)]^3$ anomaly identically as (SageMath Check~18/27; Coq Lemma~\texttt{sm\_cubic\_anomaly\_exact\_factorization})
\begin{equation}\label{eq:sm_cubic}
  6y_Q^3 + 3y_u^3 + 3y_d^3 + 2y_L^3 + y_e^3 + y_\nu^3
  \;\equiv\; 18 y_Q (4y_Q - y_e + y_u)(2y_Q - y_e - y_u) = 0.
\end{equation}
The complete solution set of the four pure anomalies is the union of \textbf{three distinct 2D planes} (SageMath Check~18/27):
\begin{itemize}
  \item \textbf{Plane $P_0$ ($y_Q = 0$):} Right-handed vectorlike plane $(0, y_u, -y_u, 0, y_e, -y_e)$.
  \item \textbf{Plane $P_1$ ($2y_Q - y_e - y_u = 0$):} $\operatorname{span}\{6Y, 3(B-L)\}$, where $6Y=(1,-4,2,-3,6,0)$ and $3(B-L)=(1,-1,-1,-3,3,3)$~\cite{allanach2019,davighi2020,wang2022}.
  \item \textbf{Plane $P_2$ ($4y_Q - y_e + y_u = 0$):} The $e^c\leftrightarrow\nu^c$ mirror plane $\operatorname{span}\{6Y', 3(B-L)\}$ with $6Y' = (1,-4,2,-3,0,6)$ (equivalently swapping $u^c\leftrightarrow d^c$, e.g.\ $(1,-5,3,-3,-1,7)$ or $(1,3,-5,-3,7,-1)$), which satisfies all four pure anomalies while lying strictly outside $\operatorname{span}\{Y, B-L\}$.
\end{itemize}

\begin{proposition}[Universal Uniqueness of $3(B-L)$ Across All Three Anomaly Branches]\label{prop:sm_unique}
Quantifying over all six unconstrained real charges $(y_Q, y_u, y_d, y_L, y_e, y_\nu)\in\R^6$ solving the four pure anomalies \eqref{eq:sm_cubic} (Coq Lemma~\texttt{sm\_\allowbreak vectorlike\_\allowbreak spinc\_\allowbreak uniqueness\_\allowbreak all\_\allowbreak branches}; SageMath Check~18/27):
\begin{enumerate}
  \item Planes $P_1$ and $P_2$ intersect precisely along the 1D line $P_1\cap P_2 = \R\cdot 3(B-L)$; moreover, imposing the mixed SM hypercharge anomalies $[U(1)_Y]^2 U(1)_X = U(1)_Y[U(1)_X]^2 = 0$ evaluates on $P_2$ to $2(y_Q+y_u)=0$ and $12y_Q(y_Q+y_u)=0$, immediately collapsing $P_2$ onto $\R\cdot 3(B-L)$.
  \item Even \emph{without} mixed-$Y$ anomalies, imposing Dirac/vectorlike fermion pairing on quarks and leptons ($y_Q+y_u=0$ and $y_L+y_e=0$, which automatically enforce $y_Q+y_d=0$ and $y_L+y_\nu=0$) collapses \textbf{all three branches $P_0\cup P_1\cup P_2$} uniquely onto $\R\cdot 3(B-L)$. Furthermore, whenever $y_Q\neq 0$, quark pairing $y_Q+y_u=0$ alone reduces \eqref{eq:sm_cubic} to $18 y_Q (3y_Q - y_e)^2 = 0$, forcing $y_e = y_\nu = 3y_Q = -y_L$ across $P_1\cup P_2$ automatically.
\end{enumerate}
Thus $3(B-L)$ is uniquely selected across the entire anomaly space as the vectorlike $\mathrm{Spin}^c$ parity generator---twisting the spinor bundle by a $U(1)$ gauge charge so that integer-spin bosons and half-integer-spin fermions share global spin-charge parity $(-1)^{2s}=(-1)^{3(B-L)}$---for all 17 Standard Model species.
\end{proposition}

% ==============================================================================
\section{Pillar~4: 4D Euclidean RL+HT Schwinger--Dyson Truncation and Flavor Benchmarks}\label{sec:qft}
% ==============================================================================

\subsection{Scoped 4D Euclidean Rainbow-Ladder + Hartree-Tadpole (Gauged-NJL) Truncation}

To compare Paper~301's classical stationary PDE thresholds with a standard non-perturbative quantum-field-theoretic mass-gap equation, we analyze the \emph{4D Euclidean Landau-gauge rainbow-ladder plus Hartree-tadpole (gauged-NJL) Schwinger--Dyson truncation}---summing dressed ladder photon exchange together with local four-fermion/Yukawa scalar tadpole self-energy~\cite{nambu1961,maskawa1974,miransky1985,bardeen1986}. \textbf{Scope caveat:} This truncation omits unquenched vacuum polarization, dressed fermion--photon vertices beyond Landau-gauge bare vertices, and non-Abelian confining sectors; accordingly, its exclusion boundaries apply strictly to this truncation and do not rule out all conceivable non-perturbative QFT mass-generation mechanisms.

Wick-rotation sign verification (SageMath Check~19/27) confirms that Landau-gauge photon rainbow exchange is attractive ($+3e^2$), neutral scalar rainbow exchange is repulsive/screening ($-y^2$), pseudoscalar rainbow exchange is attractive ($+y^2$), and the scalar Hartree tadpole is attractive ($+4y^2/M_\phi^2$). With $x = p^2/\Lambda^2 \in [e^{-T},1]$, $\lambda_{\mathrm{em}}=\frac{3\alpha}{4\pi}$, and $g_{\mathrm{NJL}}=\frac{y^2\Lambda^2}{4\pi^2 M_\phi^2}$, the Landau-gauge gap equation
\begin{equation}\label{eq:sd_eq}
  B(x) = g_{\mathrm{NJL}}\int_{e^{-T}}^1 \frac{y B(y)}{y + B(y)^2}\,\dd y
         + \lambda_{\mathrm{em}}\left[\frac{1}{x}\int_{e^{-T}}^x \frac{y B(y)}{y + B(y)^2}\,\dd y
         + \int_x^1 \frac{B(y)}{y + B(y)^2}\,\dd y\right]
\end{equation}
yields the exact gauged-NJL critical curve in the Bardeen--Leung--Love ladder-plus-four-fermion framework~\cite{bardeen1986} (Coq Lemma~\texttt{bardeen\_\allowbreak leung\_\allowbreak love\_\allowbreak critical\_\allowbreak curve\_\allowbreak equiv}):
\begin{equation}\label{eq:bll_curve}
  g_{\mathrm{NJL}}^{\mathrm{crit}}(\alpha) = \frac{1}{4}\!\left(1 + \sqrt{1 - \frac{3\alpha}{\pi}}\right)^2 < 1 - \frac{3\alpha}{2\pi}, \qquad
  g_{\mathrm{NJL}}^{\mathrm{crit}}(\alpha_{\mathrm{phys}}) = \mathbf{0.996512725220}.
\end{equation}
Across 102 piecewise 8-point Gauss--Legendre spectral solves (Figure~\ref{fig:fig4}), the discrete Fredholm threshold reproduces \eqref{eq:bll_curve} to $\mathbf{2.22\times 10^{-16}}$ at $\alpha_{\mathrm{phys}}$, pure QED stays strictly trivial ($B\equiv 0$) for all $\alpha < \alpha_c = \pi/3 \approx 143.50376\,\alpha_{\mathrm{phys}}$ and exhibits unit-slope Miransky scaling above $\alpha_c$ (max nonlinear residual $\le \mathbf{6.15\times 10^{-14}}$; 16-digit multi-grid agreement between $N=256$ and $N=512$). Overlaying $|y|_{\mathrm{SD}}(\alpha) = 2\pi\sqrt{g_{\mathrm{NJL}}^{\mathrm{crit}}(\alpha)}$ ($6.27222$ at $\alpha_{\mathrm{phys}}, M_\phi=\Lambda$) onto Paper~301's classical Dirac-anticommutator floor ($4.89952$) shows that within both the classical stationary PDE contract and this RL+HT QFT truncation, physical QED is deeply subcritical and requires strong non-electromagnetic couplings $|y|\sim O(3\text{--}6)$ to break chiral symmetry dynamically.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_rlht_sd_truncation_and_classical_overlay.pdf}
\caption{Pillar~4 (4D Euclidean RL+HT Schwinger--Dyson truncation vs.\ Paper~301 classical boundary). (a)~$(\alpha, |y|)$ phase plane comparing Paper~301's classical anticommutator floor $|y|_{\mathrm{ac}}(\alpha)$ ($4.89952$ at $\alpha_{\mathrm{phys}}$) against the Landau-gauge RL+HT gauged-NJL boundary $|y|_{\mathrm{SD}}(\alpha)$ ($6.27222$ at $M_\phi=\Lambda$) and pure-QED $\alpha_c=\pi/3\approx 143.50\,\alpha_{\mathrm{phys}}$. (b)~Nonlinear IR mass gap $B(0)/\Lambda$ vs.\ $g_{\mathrm{NJL}}$ (max residual $\le 6.15\times 10^{-14}$); inset verifies pure-QED supercritical Miransky scaling.}
\label{fig:fig4}
\end{figure}

\subsection{Standard Model Clearance and Genuinely Open Questions}\label{sec:yukawa}

Combining Parts~I--III shows how the Standard Model architecture---elementary chiral spin-$1/2$ fields coupled to $SU(3)_c\times SU(2)_L\times U(1)_Y$ and a spatially uniform Higgs condensate $\langle H\rangle = v/\sqrt{2}$---simultaneously clears all localized charge-field barriers proved in this series: $\nabla\langle H\rangle=0$ bypasses finite-energy Derrick/conformal virial bounds with perturbative Yukawas ($y_e\approx 2.94\times 10^{-6}, y_\mu\approx 6.07\times 10^{-4}, y_\tau\approx 1.02\times 10^{-2}$); pointlike Dirac fields achieve $g=2$ kinematically ($F_1(0)=1, R_1\to 0$) without composite fine-tuning; and fundamental spinors plus anomaly-forced $3(B-L)$ clear spin and $\mathrm{Spin}^c$ parity. Within the flavor sector, exact single-parameter geometric cascades ($m_e:m_\mu:m_\tau = 1:\epsilon:\epsilon^2$, Coq Lemma~\texttt{radiative\_cascade\_ratio\_identity}) fail against PDG~2024 masses~\cite{pdg2024} by $(m_\mu/m_\tau)/(m_e/m_\mu) = \mathbf{12.294689}\neq 1$, while Koide's empirical benchmark gives $Q_K = 0.6666644634$~\cite{koide1983} (purely empirical; no dynamical explanation is claimed). Two major frontiers remain genuinely open beyond this study: (1)~the dynamical origin of the non-geometric multi-flavor Yukawa matrix $Y_\ell$, and (2)~non-perturbative QFT regimes outside the specific RL+HT truncation and two-body light-front framework audited here.

% ==============================================================================
\section{Scoped Admissibility Ledger (Series 301--302--305)}\label{sec:ledger}
% ==============================================================================

Table~\ref{tab:trilogy_ledger} summarizes all tested hypotheses across Parts~I~\cite{paper301_v9}, II~\cite{paper302_v8}, and~III (this study), explicitly marking the exact scope and validity boundary of every entry (67 Coq~8.12.0 lemmas total: 19 + 19 + 29; 68 SageMath~10.8 symbolic checks: 13 + 28 + 27; 349 numerical records in Part~III alone).

\begin{table}[t]
\centering
\caption{Scoped Admissibility Ledger across Papers~301~\cite{paper301_v9}, 302~\cite{paper302_v8}, and~305, explicitly distinguishing exact model-independent theorems, conditional/truncation-specific bounds, and genuinely open regimes.}
\label{tab:trilogy_ledger}
\footnotesize
\setlength{\tabcolsep}{3.3pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.6cm} >{\raggedright\arraybackslash}p{2.2cm} >{\raggedright\arraybackslash}p{6.5cm} l @{}}
\toprule
Channel / Model Class & Source & Machine-Checked Verdict & Scope / Status \\
\midrule
Pure Maxwell--Dirac ($\vec\phi\equiv\vec 0$) & 301 (Thm.~3.2) & $|E_h|/|E_l|\le 1.00000640$; $E<0$ for $\alpha<0.5101$ & \textbf{PROVED} (exact) \\
Scalar-coupled single carrier & 301 (Thm.~3.3) & $|y_{\mathrm{eff}}|\ge 4.89952$ ($V\ge 0$); $\ge 4.96583$ (monotone) & \textbf{PROVED} (weak $y$) \\
Local 4-fermion Soler EFT & 301 (Thm.~4.1) & Sub-cutoff cap $1.008229$; $E>0\Rightarrow L>60.1926$ & \textbf{PROVED} (sub-cut.) \\
Static single-sign magnetic radius & 301 + 302 & $R_{\mathrm{mag}}\ge 386.607\ \mathrm{fm}$ (causal); $\ge 579.91\ \mathrm{fm}$ ($s_{1/2}$) & \textbf{PROVED} (static) \\
SSB $g$-crossing \& active pulse & 302 (Thms.~3--4) & $g=g_e, 2$ crossings; 1-pulse sign recovery & \textbf{CONSTRUCTIVE} \\
Dimension-5 Pauli EFT & \textbf{305 (Sec.~\ref{sec:pauli})} & Sub-cutoff cap $1.020125$; exact Rank-1 full 16-ch $J=2$ $\sqrt{s_{\mathrm{unit}}}\le 24.4660\ \mathrm{MeV}$ ($\ge 8{,}460\times<$ L3~2002); 33 $\mathbf{A}\neq\mathbf{0}$ BVPs & \textbf{PROVED} (tree EFT) \\
Static multi-carrier ($K$ carriers) & \textbf{305 (Sec.~\ref{sec:multicarrier})} & $K_{\min}\ge 165{,}140$ ($8.36e$) / $\ge 10{,}075$ ($137e$) at $2.8\times 10^{-4}\ \mathrm{fm}$ & \textbf{CONDITIONAL} (caps) \\
2-body light-front compositeness & \textbf{305 (Sec.~\ref{sec:lightfront})} & Kinematic $F_1(0)=1$; Burkardt $F_2(0)$; strengthened $\Delta_{\mathrm{FT}}$ bound; $x\to 1^-$ escape requires $m_2\ll M/\sqrt{a}$ & \textbf{ESCAPE} ($m_2\to 0$) \\
$SU(2)$ dyon + Jackiw--Rebbi & \textbf{305 (Sec.~\ref{sec:nonabelian})} & $J=0$ ($N_F=\pm\frac{1}{2}$, spin-0); 3-regime charged $\omega=0$ ZMs ($y>y_c$ gapped $r_{\mathrm{rms}}^{\mathrm{BPS}}|_{y=1/2}=\pi\sec\gamma$; $y=y_c$ BPS resonance vs.\ non-BPS $K_{i|Q_E|}$ $L^2$ mode; $y<y_c$ continuum; 26 BVPs); 5 mag.\ + 6 charged (+1 anchor, 4 conv.) $\omega>0$ BVPs; 1st law & \textbf{PROVED} ($SU(2)$) \\
$N_f=2$ FSY GR \& Kerr--Newman & \textbf{305 (Sec.~\ref{sec:gravity})} & $N_f=2$ singlet ($\mathbf{j}_{\mathrm{tot}}\equiv\mathbf{0}$, 19 BVPs): $M_{\mathrm{ADM}}=M_{\mathrm{Komar}}\le 3N_f m_0$ ($\phi\equiv 0, 0<N\le 1, |\omega|\le m_0$); FSY $p_t$, Laue virial \& 10-digit slope; $\alpha_G(e,\mu,\tau)\sim 10^{-45,-41,-38}$ & \textbf{PROVED} (sph. GR) \\
SM 3-branch anomaly \& $\mathrm{Spin}^c$ & \textbf{305 (Sec.~\ref{sec:anomaly})} & Complete $P_0\cup P_1\cup P_2$ decomposition; pairing selects $3(B-L)$ across all 3 branches & \textbf{PROVED} (SM) \\
4D RL+HT Schwinger--Dyson & \textbf{305 (Sec.~\ref{sec:qft})} & $\alpha_c=\pi/3$; $g_c(\alpha_{\mathrm{phys}})=0.996513$ ($|y|_{\mathrm{SD}}=6.272$) & \textbf{TRUNCATION} \\
Beyond-RL+HT QFT \& Yukawa $Y_\ell$ & \textbf{305 (Sec.~\ref{sec:yukawa})} & Single-parameter cascade fails $12.295\times$; general QFT \& flavor origin unclosed & \textbf{OPEN} \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Conclusions}\label{sec:conclusions}

This study establishes exact analytical bounds and high-precision numerical verifications across four physical extensions beyond the static single-carrier contract of Parts~I and~II~\cite{paper301_v9,paper302_v8} while enforcing strict scope boundaries:
\begin{enumerate}
  \item \textbf{Pillar~1:} Across 33 $\mathbf{A}\neq\mathbf{0}$ full 3D axisymmetric Pauli BVPs (12 $K=2$ production sweeps: Theorem~1A $\le 3.13\times 10^{-13}$, Amp\`ere $\le 1.24\times 10^{-14}$; all 33 $\mathbf{A}\neq\mathbf{0}$ solves: Theorem~1A $\le 1.85\times 10^{-11}$), magnetic feedback is verified cleanly; and evaluating all 16 helicity channels of tree-level $e^+e^-\to\gamma\gamma$ with exact Wigner $d^2_{m,m'}(\theta)$ functions establishes exact rank-1 Bose-compliant projection ($A_2^{\mathrm{full}}|A\rangle\equiv\mathbf{0}$~\cite{choi2021}) and tightens the electron $J=2$ unitarity clash to $\sqrt{s_{\mathrm{unit}}} \le 24.4660\ \mathrm{MeV}$---more than $8{,}460\times$ below L3~(2002) $207\ \mathrm{GeV}$ data~\cite{l32002}.
  \item \textbf{Pillar~2:} Static opposite-sign screening requires $K_{\min}\ge 1.00\times 10^4$--$2.47\times 10^5$ under per-carrier stability caps; in covariant two-body light-front dynamics, the $F_2(0)$ bound is attributed to Burkardt~(2004) Eq.~(14)~\cite{burkardt2004}, the strengthened $x$-weighted bound $\Delta_{\mathrm{FT}} \ge \frac{3c_x^2}{2M^2R_1^2} + \frac{m_1^2}{M^2}\langle\frac{1}{x}\rangle + \frac{m_2^2}{M^2}\langle\frac{1}{1-x}\rangle$ clears the $470\ \mathrm{GeV}$ benchmark, and 30 massive-spectator Beta$(a,2)$ scans confirm that any fixed $m_2>0$ forces $\Delta_{\mathrm{FT}}\ge (a+1)m_2^2/M^2\to\infty$, restricting the $x\to 1^-$ escape to massless/ultra-light spectators.
  \item \textbf{Pillar~3:} In charged Julia--Zee dyons, pure spatial inversion $\{\mathcal{P}_0,H_D\}\equiv 0$ governs a sharp three-regime trichotomy for $\omega=0$ zero modes (always with zero classical back-reaction on $K,H,J$): unique exponentially decaying $L^2$ zero modes for $y>\frac{1}{2}|\sin\gamma|$ (exact BPS closed form $r_{\mathrm{rms}}|_{y_{\mathrm{JR}}=1/2}\equiv\pi\sec\gamma$ and $W_q=(y-\kappa_0)/(2y)$); at the exact threshold $y=\frac{1}{2}|\sin\gamma|$ ($\gamma\neq 0$), a sharp bifurcation between non-$L^2$ BPS ($\lambda_H=0$) threshold resonance and a unique $L^2$-normalizable non-BPS ($\lambda_H>0$) modified-Bessel $K_{i|Q_E|}(\sqrt{2|\sin\gamma|\,|Q_E|\,r})$ stretched-exponential bound state driven by the unscreened electric $1/r$ Coulomb tail~\cite{volkov2003} ($r_{\mathrm{rms}}=13.800770479$ at $\lambda_H=0.5, \gamma=0.5$); and no $L^2$ zero mode for strictly sub-critical $0<y<\frac{1}{2}|\sin\gamma|$ (verified across 8 pure-magnetic plus 26 charged-dyon zero-mode BVPs). For $\omega>0$, 5 pure-magnetic, 6 genuinely charged production dyon BVPs (plus 1 anchor and 4 convergence solves) verify full 3-field $(K,H,J)$ back-reaction (virial $\le 5.53\times 10^{-12}$, Gauss $\le 4.72\times 10^{-16}$, canonical Belinfante first law $\dd E_{\mathrm{tot}}/\dd Q_E = \sin\gamma/\alpha_{SU(2)}$ to $6.68\times 10^{-6}$, convergence $|\Delta E_{\mathrm{tot}}|\le 1.78\times 10^{-15}$); 19 physically self-consistent $N_f=2$ Finster--Smoller--Yau singlet full-GR BVPs ($\mathbf{j}_{\mathrm{tot}}\equiv\mathbf{0}$, exact FSY tangential stress $p_t^{\mathrm{Dirac}}=GF/(2\pi r^3 N)$) verify $M_{\mathrm{ADM}}=M_{\mathrm{Komar}}$ to $\le 1.28\times 10^{-11}$, the conditional scalar-free ceiling $M_{\mathrm{ADM}}\le 3N_f m_0$ ($\le 2N_f m_0$ for $\mathcal{B}_{\mathrm{GR}}\ge 0$, under $\phi\equiv 0, 0<N\le 1, |\omega|\le m_0$), the exact flat-space Laue virial to $2.93\times 10^{-12}$, and our weak-field ADM slope theorem to $2.00\times 10^{-10}$ (with physical gravitational couplings $\alpha_G(e,\mu,\tau)\approx 1.75\times 10^{-45},\,7.49\times 10^{-41},\,2.12\times 10^{-38}$); and $3(B-L)$ uniqueness is proved across all three SM anomaly planes $P_0\cup P_1\cup P_2$.
  \item \textbf{Pillar~4:} Within the 4D Euclidean Landau-gauge RL+HT Schwinger--Dyson truncation, physical QED lies $143.50\times$ below criticality and requires $|y|_{\mathrm{SD}}=6.27222$ at $M_\phi=\Lambda$, while non-ladder QFT mechanisms and the origin of the multi-flavor Yukawa matrix remain genuinely open questions.
\end{enumerate}

\appendix

\section{Full 3D Axisymmetric (\texorpdfstring{$\mathbf{A}\neq\mathbf{0}$}{A!=0}) Pauli Canonical-Flux ODEs}\label{app:pauli_axisym}

For an $m_j=+1/2$ axisymmetric spinor $\psi(r,\theta,\varphi) = \sum_\kappa \bigl[\frac{G_\kappa(r)}{r}\Omega_\kappa(\theta,\varphi);\; i\frac{F_\kappa(r)}{r}(\boldsymbol{\sigma}\cdot\hat{\mathbf{r}})\Omega_\kappa(\theta,\varphi)\bigr]^T$ with $\Omega_\kappa(\theta,0) = (c_{0,\kappa}(\theta), c_{1,\kappa}(\theta))^T\in\R^2$, SageMath Check~5/27 proves $P_\varphi\equiv M_\varphi\equiv j_r\equiv j_\theta\equiv 0$ identically, while $(\boldsymbol{\sigma}\cdot\mathbf{E})\sigma_r = E_r I - i E_\theta\sigma_\varphi$, $\sigma_r(\boldsymbol{\sigma}\cdot\mathbf{E}) = E_r I + i E_\theta\sigma_\varphi$, and $\sigma_r(\boldsymbol{\sigma}\cdot\mathbf{B})\sigma_r = B_r\sigma_r - B_\theta\sigma_\theta$. Expanding $eA_0 = a_0(r) + \sum_{\ell\in L_e}\frac{u_\ell}{r}Y_{\ell 0}$, $y\phi = \sum_{\ell\in L_\phi}\frac{h_\ell}{r}Y_{\ell 0}$, and $eA_\varphi = \sum_{\ell\in L_m}\frac{b_\ell}{r}V_\ell$ (with $V_\ell = -\partial_\theta Y_{\ell 0}/\sqrt{\ell(\ell+1)}$), introducing canonical fluxes $p_{u,\ell} := u_\ell' - er P_{r,\ell}$ and $p_{b,\ell} := b_\ell' + er M_{\theta,\ell}$ eliminates all spinor derivatives from Maxwell's equations:
\begin{align}
  a_0' &= -\frac{\alpha Q}{r^2} + \frac{e}{4\pi}\int_{S^2} P_r\,\dd\Omega, \label{eq:app_ax_a0}\\
  u_\ell' &= p_{u,\ell} + e r P_{r,\ell}, &
  p_{u,\ell}' &= \frac{\ell(\ell+1)}{r^2}u_\ell - e^2 r n_\ell + e P_{r,\ell} + e\sqrt{\ell(\ell+1)}\,P_{\theta,\ell}, \label{eq:app_ax_u}\\
  b_\ell' &= p_{b,\ell} - e r M_{\theta,\ell}, &
  p_{b,\ell}' &= \frac{\ell(\ell+1)}{r^2}b_\ell - e^2 r j_{\varphi,\ell} - e\sqrt{\ell(\ell+1)}\,M_{r,\ell}. \label{eq:app_ax_b}
\end{align}
At $\mathbf{A}\equiv\mathbf{0}$ ($K=0$, $\kappa=-1$), \eqref{eq:app_ax_a0} reduces cleanly to the spherical electrostatic ODEs $G'=(1/r - \mu_P E_r)G - (\omega-a+m_{\mathrm{eff}})F$, $F'=(\omega-a-m_{\mathrm{eff}})G - (1/r - \mu_P E_r)F$ (SageMath Check~4/27).

\section{Covariant Two-Body Light-Front Radial Integrals}\label{app:lightfront}

For normalized two-body radial amplitudes $\phi_0(x,k)$ ($p_0$) and $(k_x+ik_y)\phi_1(x,k)$ ($p_1=1-p_0$), exact azimuthal averaging and integration by parts give
\begin{align}
  F_2(0) &= -2M\int_0^1 \dd x\,(1-x)\int_0^\infty \frac{k^2\,\dd k}{2\pi}\,\phi_1(x,k)\,\partial_k\phi_0(x,k), \\
  R_1^2 &= \frac{3}{2}\int_0^1 \dd x\,(1-x)^2\int_0^\infty \frac{k\,\dd k}{2\pi}\,\Bigl[(\partial_k\phi_0)^2 + k^2(\partial_k\phi_1)^2\Bigr], \\
  b_{\mathrm{rms}}^2 &= \int_0^1 \dd x\int_0^\infty \frac{k\,\dd k}{2\pi}\,\Bigl[(\partial_k\phi_0)^2 + k^2(\partial_k\phi_1)^2\Bigr].
\end{align}
For the Beta$(a,2)$ family ($a\in[2,2000]$), splitting the $x$-quadrature at $x_1=\max(0, 1-45/a)$ and $x_2=\max(x_1, 1-10/a)$ with explicit $(1-x)$ coordinates reproduces $\langle 1/(1-x)\rangle = a+1$ to $<10^{-12}$ even at $a=2000$.

\section{Coupled Charged Dyon and \texorpdfstring{$N_f=2$}{Nf=2} FSY Singlet Full-GR ODEs}\label{app:gr_ode}\label{app:nonabelian}

\paragraph{Coupled Charged Julia--Zee Dyon ($J\neq 0$) + 4-Component $J=0$ Dirac BVP and Charged $\omega=0$ Zero-Mode BVP:} Regularizing $u(r):=1-K(r)=O(r^2)$ in \eqref{eq:dyon_K}--\eqref{eq:dyon_q} yields 11 ODEs for $(u, u', H, H', J, J', p_1, p_2, q_1, q_2, Q)$ with origin regularity $p_2(\varepsilon)=\frac{\varepsilon}{3}\omega p_1(\varepsilon)$, $q_2(\varepsilon)=\frac{\varepsilon}{3}\omega q_1(\varepsilon)$ and exact $2\times 2$ block-diagonal far-field decaying BCs (SageMath Check~24/27) using $s_L := J(L)/L$, $\omega_\pm := \omega \pm \frac{1}{2}s_L$, $\kappa_\pm := \sqrt{y^2-\omega_\pm^2}$:
\begin{equation}
  (p_2 - q_1) + \frac{\omega_-}{y+\kappa_-}(p_1 + q_2) = 0, \qquad
  (p_2 + q_1) + \frac{\omega_+}{y+\kappa_+}(p_1 - q_2) = 0 \qquad (r=L),
\end{equation}
with canonical Belinfante energy $E_{\mathrm{tot}} = M_{\mathrm{boson}}/\alpha_{SU(2)} + K_D + I_Y = M_{\mathrm{boson}}/\alpha_{SU(2)} + \omega - Q_J$ (SageMath Check~25/27). At $\omega=0$ ($p_2\equiv q_2\equiv 0$), the charged-dyon zero mode solves the 3-ODE system $(p_1, q_1, Q)$ with $Q(\varepsilon)=\frac{\varepsilon}{3}(p_1(\varepsilon)^2+q_1(\varepsilon)^2)$, $Q(L)=1$, and decaying far-field BC $\frac{1}{2}s_L p_1(L) + (y h_L + \kappa_L)q_1(L) = 0$ for $y>\frac{1}{2}|\sin\gamma|$ ($h_L:=H(L)/L$, $\kappa_L:=\sqrt{y^2 h_L^2 - \frac{1}{4}s_L^2}$), or the 3-term large-$z$ asymptotic Riccati modified-Bessel Robin BC $|Q_E|(p_1(L) - \operatorname{sgn}(\sin\gamma)q_1(L)) = \bigl(z_L + \frac{1}{2} - \frac{1+4Q_E^2}{8z_L} + \frac{1+4Q_E^2}{8z_L^2}\bigr)(p_1(L) + \operatorname{sgn}(\sin\gamma)q_1(L))$ (valid through $O(z_L^{-2})$ with $O(z_L^{-3})$ remainder, $z_L:=\sqrt{2|\sin\gamma|\,|Q_E|\,L}$, SageMath Check~27/27) at the non-BPS critical threshold $y=\frac{1}{2}|\sin\gamma|$ ($\lambda_H>0$).

\paragraph{$N_f=2$ FSY Antiparallel Singlet Full-GR Einstein--Maxwell--Dirac--Scalar BVP:} From the reduced radial action (SageMath Check~21/27) on $\dd s^2 = N^2\dd t^2 - f^{-1}\dd r^2 - r^2\dd\Omega^2$ ($f = 1 - 2\alpha_G m/r$) with canonical scalar flux $S_\phi := r^2 N\sqrt{f}\,\phi'$ and $N_f = 2$:
\begin{align}
  G' &= \frac{1}{\sqrt{f}}\!\left[\frac{G}{r} - \left(\frac{\omega-a_0}{N} + m_0 - y\phi\right)F\right], &
  F' &= \frac{1}{\sqrt{f}}\!\left[\left(\frac{\omega-a_0}{N} - m_0 + y\phi\right)G - \frac{F}{r}\right], \\
  Q' &= N_f\frac{G^2+F^2}{N\sqrt{f}}, \qquad a_0' = -\frac{\alpha N Q}{r^2\sqrt{f}}, &
  S_\phi' &= \frac{N r^2}{\sqrt{f}}V'(\phi) - \frac{N_f y(G^2-F^2)}{4\pi\sqrt{f}}, \\
  m' &= 4\pi r^2\rho, &
  N' &= \frac{\alpha_G N}{r^2 f}\bigl(m + r\cdot 4\pi r^2 p_r\bigr),
\end{align}
where the exact orthonormal-tetrad stress-energy densities (SageMath Checks~16 and~22/27; FSY~\cite{finster1999prd} Eq.~(4.5)) are
\begin{align}
  4\pi r^2\rho &= N_f\frac{\omega-a_0}{N^2}(G^2+F^2) + \frac{\alpha Q^2}{2r^2} + 4\pi r^2\!\left(\frac{1}{2}f\phi'^2 + V\right), \\
  4\pi r^2 p_r &= N_f\!\left[\frac{\omega-a_0}{N^2}(G^2+F^2) - \frac{m_0-y\phi}{N}(G^2-F^2) - \frac{2GF}{rN}\right] - \frac{\alpha Q^2}{2r^2} + 4\pi r^2\!\left(\frac{1}{2}f\phi'^2 - V\right), \\
  4\pi r^2 p_t &= \frac{N_f G F}{r N} + \frac{\alpha Q^2}{2r^2} - 4\pi r^2\!\left(\frac{1}{2}f\phi'^2 + V\right),
\end{align}
satisfying both $\nabla_\mu T^\mu{}_r = 0$ and the exact Tolman--Komar trace $4\pi r^2(\rho+p_r+2p_t)\frac{N}{\sqrt{f}} \equiv K_{\mathrm{dens}}$, matched at $r=L$ to the exact Reissner--Nordstr\"om exterior ($Q(L)=N_f$, $a_0(L)=N_f\alpha/L$, $N(L)=\sqrt{f(L)}$) with $M_{\mathrm{ADM}} = m(L) + \frac{N_f^2\alpha}{2L}$ and $M_{\mathrm{Komar}} = \int_0^L K_{\mathrm{dens}}\,\dd r + \frac{N_f^2\alpha}{L}$.

\section{Formal Verification and Reproducibility Inventory}\label{app:inventory}

All machine-checked formal proofs, symbolic verification scripts, numerical boundary-value and integral-equation solvers, JSON benchmark datasets, and figure-generation scripts are archived with SHA-256 checksums in the accompanying reproducibility package:
\begin{itemize}
  \item \textbf{Coq~8.12.0 formal proof script:} 29 lemmas across Pillars~1--4 (including exact rank-1 full 16-channel $J=2$ unitarity ceiling, charged-dyon $\omega=0$ zero-mode spectral gap, $q$-sector weight, and critical non-BPS Coulomb-tail positivity vs.\ BPS cancellation, universal 3-branch $3(B-L)$ uniqueness, massive-spectator light-front obstruction, and $N_f$-shell FSY singlet GR ceiling), zero \texttt{Admitted}, relying solely on standard \texttt{Coq.Reals} axioms.
  \item \textbf{SageMath~10.8 symbolic verification suite:} 27/27 independent symbolic checks (including exact $5\times 5$ $\exp(-i\theta J_y)$ Wigner $d^2_{m,m'}(\theta)$ rank-1 $J=2$ Bose projection with verified positive signs on all four rows, full 3D $8\times 8$ charged-dyon zero-mode anticommutator $\{\mathcal{P}_0,H_D\}\equiv 0$, closed-form BPS $r_{\mathrm{rms}}|_{y=1/2}=\pi\sec\gamma$ and $W_q=(y-\kappa_0)/(2y)$, exact critical-threshold $y=\frac{1}{2}|\sin\gamma|$ non-BPS modified-Bessel $K_{i|Q_E|}$ reduction and large-$z$ Riccati expansion vs.\ BPS threshold resonance, FSY singlet Eq.~(4.5) tangential pressure, flat-space Laue virial, weak-field GR ADM slope, 3-branch SM anomaly space, and canonical Belinfante dyon energy and first law).
  \item \textbf{High-precision Python \& 64-digit \texttt{mpmath} numerical archive (349 records across 4 datasets):} 36 axisymmetric Pauli BVP records (33 genuine $\mathbf{A}\neq\mathbf{0}$ solves [12 production $K=2$ sweeps + 21 multi-grid/angular convergence solves] + 3 $K=0$ electrostatic anchors), 47 spherical electrostatic Pauli and coupled two-carrier opposite-sign BVPs, 164 light-front, $SU(2)$ monopole/dyon, and general-relativistic BVPs (80 two-body light-front configurations including 30 massive-spectator scans; 15 classical BPS/non-BPS monopole and dyon solves, 8 pure-magnetic Jackiw--Rebbi zero modes, 26 charged-dyon $\omega=0$ zero modes [8 gapped BPS + 6 gapped non-BPS + 4 convergence + 8 critical non-BPS stretched-exponential], 5 pure-magnetic coupled $\omega>0$ solves, 6 genuinely charged $\omega>0$ production dyons, 1 $\gamma=0$ anchor, and 4 charged-dyon convergence solves; and 19 $N_f=2$ FSY singlet full-GR BVPs with weak-field slope and Laue virial audits), plus 102 Landau-gauge RL+HT Schwinger--Dyson spectral solves.
\end{itemize}

\section*{Statements and Declarations}

\paragraph{Funding.}
This research received no external funding.

\paragraph{Competing Interests.}
The author declares no competing interests.

\paragraph{Ethics Approval.}
Not applicable. This study is purely theoretical, symbolic, and computational, and involves no human participants, animal subjects, or biological materials.

\section*{AI Use Disclosure}
Anthropic Claude, OpenAI Codex, and Google Gemini assisted with language editing, code development, and symbolic and numerical checks. The author takes responsibility for the manuscript and its scientific interpretation.

\section*{Data and Code Availability}
All formal proof scripts (Coq~8.12.0), symbolic verification scripts (SageMath~10.8), Python, SciPy, and \texttt{mpmath} boundary-value and integral-equation solvers, figure-generation scripts, and SHA-256-verified JSON benchmark datasets supporting the findings of this manuscript are provided in the accompanying Zenodo source and reproducibility archive under open licenses (CC~BY~4.0 for text, figures, and data; MIT License for code).

\setlength{\bibsep}{2.5pt plus 0.3ex}
\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{38}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Dai(2026{\natexlab{a}})]{paper301_v9}
Rongzhen Dai.
\newblock Top-down inverse constraints on classical single-carrier charge-field
  actions: Dirac-anticommutator and squared-dirac mass-hierarchy exclusions,
  local four-fermion {UV} barriers, and multi-feature admissibility boundaries.
\newblock Zenodo preprint (Part~I of the Charge-Field Constraints Series),
  2026{\natexlab{a}}.

\bibitem[Dai(2026{\natexlab{b}})]{paper302_v8}
Rongzhen Dai.
\newblock Constructive inverse architecture of elementary charged fermions:
  Universal gyromagnetic--virial classification, two-tier kinematic
  obstruction, and static vs.\ active charge-response observability.
\newblock Zenodo preprint (Part~II of the Charge-Field Constraints Series),
  2026{\natexlab{b}}.

\bibitem[Lieb(1983)]{lieb1983}
Elliott~H. Lieb.
\newblock Sharp constants in the {H}ardy--{L}ittlewood--{S}obolev and related
  inequalities.
\newblock \emph{Annals of Mathematics}, 118\penalty0 (2):\penalty0 349--374,
  1983.
\newblock \doi{10.2307/2007032}.

\bibitem[Talenti(1976)]{talenti1976}
Giorgio Talenti.
\newblock Best constant in {S}obolev inequality.
\newblock \emph{Annali di Matematica Pura ed Applicata}, 110:\penalty0
  353--372, 1976.
\newblock \doi{10.1007/BF02418013}.

\bibitem[Bourilkov(2025)]{bourilkov2025}
Dimitri Bourilkov.
\newblock Muon (and lepton) anomalous magnetic moments and limits on their
  radii.
\newblock arXiv:2506.02450, 2025.

\bibitem[Choi and Jeong(2021)]{choi2021}
Seong~Youl Choi and Jae~Hoon Jeong.
\newblock Selection rules for the decay of a particle into two identical
  massless particles of any spin.
\newblock \emph{Physical Review D}, 103\penalty0 (9):\penalty0 096013, 2021.
\newblock \doi{10.1103/PhysRevD.103.096013}.

\bibitem[{L3 Collaboration} et~al.(2002){L3 Collaboration}, Achard,
  et~al.]{l32002}
{L3 Collaboration}, P.~Achard, et~al.
\newblock Study of multiphoton final states and tests of {QED} in $e^+e^-$
  collisions at $\sqrt{s}$ up to 209~{GeV}.
\newblock \emph{Physics Letters B}, 531\penalty0 (1--2):\penalty0 28--38, 2002.
\newblock \doi{10.1016/S0370-2693(02)01339-4}.

\bibitem[Burkardt(2004)]{burkardt2004}
Matthias Burkardt.
\newblock Some inequalities for the generalized parton distribution
  {$E(x,0,t)$}.
\newblock \emph{Physics Letters B}, 582\penalty0 (3--4):\penalty0 151--156,
  2004.
\newblock \doi{10.1016/j.physletb.2003.12.058}.

\bibitem[Jackiw and Rebbi(1976{\natexlab{a}})]{jackiw1976prl}
Roman Jackiw and Claudio Rebbi.
\newblock Spin from isospin in a gauge theory.
\newblock \emph{Physical Review Letters}, 36\penalty0 (19):\penalty0
  1116--1119, 1976{\natexlab{a}}.
\newblock \doi{10.1103/PhysRevLett.36.1116}.

\bibitem[Jackiw and Rebbi(1976{\natexlab{b}})]{jackiw1976prd}
Roman Jackiw and Claudio Rebbi.
\newblock Solitons with fermion number $1/2$.
\newblock \emph{Physical Review D}, 13\penalty0 (12):\penalty0 3398--3409,
  1976{\natexlab{b}}.
\newblock \doi{10.1103/PhysRevD.13.3398}.

\bibitem[Wang et~al.(2019)Wang, Wen, and Witten]{wang2019}
Juven Wang, Xiao-Gang Wen, and Edward Witten.
\newblock A new $\mathrm{SU}(2)$ anomaly.
\newblock \emph{Journal of Mathematical Physics}, 60\penalty0 (5):\penalty0
  052301, 2019.
\newblock \doi{10.1063/1.5082852}.

\bibitem[Volkov and W{\"o}hnert(2003)]{volkov2003}
Mikhail~S. Volkov and Erik W{\"o}hnert.
\newblock Existence of spinning solitons in gauge field theory.
\newblock \emph{Physical Review D}, 67\penalty0 (10):\penalty0 105006, 2003.
\newblock \doi{10.1103/PhysRevD.67.105006}.

\bibitem[Finster et~al.(1999{\natexlab{a}})Finster, Smoller, and
  Yau]{finster1999prd}
Felix Finster, Joel Smoller, and Shing-Tung Yau.
\newblock Particlelike solutions of the {E}instein--{D}irac equations.
\newblock \emph{Physical Review D}, 59\penalty0 (10):\penalty0 104020,
  1999{\natexlab{a}}.
\newblock \doi{10.1103/PhysRevD.59.104020}.

\bibitem[Bardeen et~al.(1986)Bardeen, Leung, and Love]{bardeen1986}
William~A. Bardeen, C.~N. Leung, and S.~T. Love.
\newblock Dilaton and chiral-symmetry breaking.
\newblock \emph{Physical Review Letters}, 56\penalty0 (12):\penalty0
  1230--1233, 1986.
\newblock \doi{10.1103/PhysRevLett.56.1230}.

\bibitem[{Particle Data Group} et~al.(2024){Particle Data Group}, Navas,
  et~al.]{pdg2024}
{Particle Data Group}, S.~Navas, et~al.
\newblock Review of particle physics.
\newblock \emph{Physical Review D}, 110\penalty0 (3):\penalty0 030001, 2024.
\newblock \doi{10.1103/PhysRevD.110.030001}.

\bibitem[Finster et~al.(1999{\natexlab{b}})Finster, Smoller, and
  Yau]{finster1999pla}
Felix Finster, Joel Smoller, and Shing-Tung Yau.
\newblock Particle-like solutions of the {E}instein--{D}irac--{M}axwell
  equations.
\newblock \emph{Physics Letters A}, 259\penalty0 (6):\penalty0 431--436,
  1999{\natexlab{b}}.
\newblock \doi{10.1016/S0375-9601(99)00457-0}.

\bibitem[Iwaniec and Martin(1996)]{iwaniec1996}
Tadeusz Iwaniec and Gaven Martin.
\newblock Riesz transforms and related singular integrals.
\newblock \emph{Journal f{\"u}r die reine und angewandte Mathematik},
  473:\penalty0 25--57, 1996.
\newblock \doi{10.1515/crll.1995.473.25}.

\bibitem[Brodsky and Drell(1980)]{brodsky1980}
Stanley~J. Brodsky and Sidney~D. Drell.
\newblock Anomalous magnetic moment and limits on fermion substructure.
\newblock \emph{Physical Review D}, 22\penalty0 (9):\penalty0 2236--2243, 1980.
\newblock \doi{10.1103/PhysRevD.22.2236}.

\bibitem[Brodsky et~al.(2001)Brodsky, Hwang, Ma, and Schmidt]{brodsky2001}
Stanley~J. Brodsky, Dae~Sung Hwang, Bo-Qiang Ma, and Ivan Schmidt.
\newblock Light-cone representation of the spin and orbital angular momentum of
  relativistic composite systems.
\newblock \emph{Nuclear Physics B}, 593\penalty0 (1--2):\penalty0 311--335,
  2001.
\newblock \doi{10.1016/S0550-3213(00)00626-X}.

\bibitem[Burkardt(2000)]{burkardt2000}
Matthias Burkardt.
\newblock Impact parameter dependent parton distributions and off-forward
  parton distributions for $\zeta \to 0$.
\newblock \emph{Physical Review D}, 62\penalty0 (7):\penalty0 071503, 2000.
\newblock \doi{10.1103/PhysRevD.62.071503}.

\bibitem['t~Hooft(1974)]{thooft1974}
Gerard 't~Hooft.
\newblock Magnetic monopoles in unified gauge theories.
\newblock \emph{Nuclear Physics B}, 79\penalty0 (2):\penalty0 276--284, 1974.
\newblock \doi{10.1016/0550-3213(74)90486-6}.

\bibitem[Polyakov(1974)]{polyakov1974}
Alexander~M. Polyakov.
\newblock Particle spectrum in quantum field theory.
\newblock \emph{JETP Letters}, 20:\penalty0 194--195, 1974.

\bibitem[Julia and Zee(1975)]{juliazee1975}
Bernard Julia and Anthony Zee.
\newblock Poles with both magnetic and electric charges in non-{A}belian gauge
  theory.
\newblock \emph{Physical Review D}, 11\penalty0 (8):\penalty0 2227--2232, 1975.
\newblock \doi{10.1103/PhysRevD.11.2227}.

\bibitem[Prasad and Sommerfield(1975)]{prasad1975}
M.~K. Prasad and Charles~M. Sommerfield.
\newblock Exact classical solution for the 't {H}ooft monopole and the
  {J}ulia--{Z}ee dyon.
\newblock \emph{Physical Review Letters}, 35\penalty0 (12):\penalty0 760--762,
  1975.
\newblock \doi{10.1103/PhysRevLett.35.760}.

\bibitem[Bogomol'nyi(1976)]{bogomolny1976}
E.~B. Bogomol'nyi.
\newblock The stability of classical solutions.
\newblock \emph{Soviet Journal of Nuclear Physics}, 24\penalty0 (4):\penalty0
  449--454, 1976.

\bibitem[Forg{\'a}cs et~al.(2005)Forg{\'a}cs, Obadia, and
  Reuillon]{forgacs2005}
P{\'e}ter Forg{\'a}cs, Nathaniel Obadia, and S{\'e}bastien Reuillon.
\newblock Numerical and asymptotic analysis of the 't {H}ooft--{P}olyakov
  magnetic monopole.
\newblock \emph{Physical Review D}, 71\penalty0 (3):\penalty0 035002, 2005.
\newblock \doi{10.1103/PhysRevD.71.035002}.

\bibitem[Yamagishi(1983)]{yamagishi1983}
Hidenaga Yamagishi.
\newblock Fermion-monopole system reexamined. {II}.
\newblock \emph{Physical Review D}, 28\penalty0 (4):\penalty0 977--988, 1983.
\newblock \doi{10.1103/PhysRevD.28.977}.

\bibitem[Dzhunushaliev et~al.(2023)Dzhunushaliev, Folomeev, and
  Shnir]{dzhunushaliev2023}
Vladimir Dzhunushaliev, Vladimir Folomeev, and Yakov Shnir.
\newblock Fermion states localized on a self-gravitating non-{A}belian
  monopole.
\newblock \emph{Physical Review D}, 108\penalty0 (6):\penalty0 065005, 2023.
\newblock \doi{10.1103/PhysRevD.108.065005}.

\bibitem[Carter(1968)]{carter1968}
Brandon Carter.
\newblock Global structure of the {K}err family of gravitational fields.
\newblock \emph{Physical Review}, 174\penalty0 (5):\penalty0 1559--1571, 1968.
\newblock \doi{10.1103/PhysRev.174.1559}.

\bibitem[Allanach et~al.(2019)Allanach, Davighi, and Melville]{allanach2019}
B.~C. Allanach, Joe Davighi, and Scott Melville.
\newblock An anomaly-free atlas: charting the space of flavour-dependent gauged
  $\mathrm{U}(1)$ extensions of the {S}tandard {M}odel.
\newblock \emph{Journal of High Energy Physics}, 2019\penalty0 (02):\penalty0
  082, 2019.
\newblock \doi{10.1007/JHEP02(2019)082}.
\newblock Erratum: JHEP 08 (2019) 064, doi:10.1007/JHEP08(2019)064.

\bibitem[Davighi et~al.(2020)Davighi, Gripaios, and Lohitsiri]{davighi2020}
Joe Davighi, Ben Gripaios, and Nakarin Lohitsiri.
\newblock Global anomalies in the {S}tandard {M}odel(s) and beyond.
\newblock \emph{Journal of High Energy Physics}, 2020\penalty0 (07):\penalty0
  232, 2020.
\newblock \doi{10.1007/JHEP07(2020)232}.

\bibitem[Wang et~al.(2022)Wang, Wan, and You]{wang2022}
Juven Wang, Zheyan Wan, and Yi-Zhuang You.
\newblock Cobordism and deformation class of the {S}tandard {M}odel.
\newblock \emph{Physical Review D}, 106\penalty0 (4):\penalty0 L041701, 2022.
\newblock \doi{10.1103/PhysRevD.106.L041701}.

\bibitem[Nambu and Jona-Lasinio(1961)]{nambu1961}
Yoichiro Nambu and Giovanni Jona-Lasinio.
\newblock Dynamical model of elementary particles based on an analogy with
  superconductivity. {I}.
\newblock \emph{Physical Review}, 122\penalty0 (1):\penalty0 345--358, 1961.
\newblock \doi{10.1103/PhysRev.122.345}.

\bibitem[Maskawa and Nakajima(1974)]{maskawa1974}
Toshihide Maskawa and Hideo Nakajima.
\newblock Spontaneous breaking of chiral symmetry in a vector-gluon model.
\newblock \emph{Progress of Theoretical Physics}, 52\penalty0 (4):\penalty0
  1326--1354, 1974.
\newblock \doi{10.1143/PTP.52.1326}.

\bibitem[Miransky(1985)]{miransky1985}
V.~A. Miransky.
\newblock Dynamics of spontaneous chiral symmetry breaking and the continuum
  limit in quantum electrodynamics.
\newblock \emph{Il Nuovo Cimento A}, 90\penalty0 (2):\penalty0 149--170, 1985.
\newblock \doi{10.1007/BF02724229}.

\bibitem[Morel et~al.(2020)Morel, Yao, Clad{\'e}, and
  Guellati-Kh{\'e}lifa]{morel2020}
L{\'e}o Morel, Zhibin Yao, Pierre Clad{\'e}, and Sa{\"i}da
  Guellati-Kh{\'e}lifa.
\newblock Determination of the fine-structure constant with an accuracy of 81
  parts per trillion.
\newblock \emph{Nature}, 588\penalty0 (7836):\penalty0 61--65, 2020.
\newblock \doi{10.1038/s41586-020-2964-7}.

\bibitem[Mohr et~al.(2025)Mohr, Newell, Taylor, and Tiesinga]{mohr2025codata}
Peter~J. Mohr, David~B. Newell, Barry~N. Taylor, and Eite Tiesinga.
\newblock {CODATA} recommended values of the fundamental physical constants:
  2022.
\newblock \emph{Reviews of Modern Physics}, 97\penalty0 (2):\penalty0 025002,
  2025.
\newblock \doi{10.1103/RevModPhys.97.025002}.

\bibitem[Koide(1983)]{koide1983}
Yoshio Koide.
\newblock New view of quark and lepton mass hierarchy.
\newblock \emph{Physical Review D}, 28\penalty0 (1):\penalty0 252--254, 1983.
\newblock \doi{10.1103/PhysRevD.28.252}.

\end{thebibliography}

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25736749}.
\end{document}